\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\Pp}{P^{+}}
\newcommand{\Cc}{C^{\circ}}
\newcommand{\li}{\operatorname{li}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\eps}{\varepsilon}
\newcommand{\bzero}{\beta_{0}}
\newcommand{\ee}{\mathrm{e}}

\begin{document}

\title[A question of Alford, Granville and Pomerance]{On a question of Alford, Granville and Pomerance}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 25 December 2026; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25622085}{10.5281/zenodo.25622085}}

\subjclass[2020]{Primary 11N25; Secondary 11A51, 11N13, 11N36}
\keywords{Carmichael numbers, Korselt's criterion, Lucas--Carmichael numbers, Korselt numbers,
smooth shifted primes, generalised Riemann hypothesis}

\begin{abstract}
Let $a$ and $b$ be non-zero integers. In 1994 Alford, Granville and Pomerance asked for
squarefree composite integers $n$ such that $p-a$ divides $n-b$ for every prime $p$ dividing $n$.
Assuming the generalised Riemann hypothesis for Dirichlet $L$-functions, we prove that there are
infinitely many such $n$ prime to $b$ if and only if $a$ is even or $b$ is odd; their number up to
$T$ is then at least $T^{0.59}$, and at least $T^{0.70}$ when every prime factor of $b$ divides $a$.
The case $b=a$ answers a question of Wright, and $a=b=-1$ gives Lucas--Carmichael numbers. We also
determine, under GRH, which squarefree integers divide infinitely many such $n$ prime to $b$, and
treat rational Korselt bases. The proof extends an argument of Granville with Claude from the residue class $1$ to an
arbitrary class.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

By Korselt's criterion \cite{Kor}, a squarefree composite integer $n$ is a Carmichael number if and
only if $p-1$ divides $n-1$ for every prime $p$ dividing $n$. Alford, Granville and Pomerance
\cite{AGP} proved that there are infinitely many Carmichael numbers, and in the introduction of
their paper made the following remark (\cite[p.~708]{AGP}; the bracketed references are theirs, and
the passage is reproduced in \cite[pp.~1--2]{W15}):

\begin{quote}
One can modify our proof to show that for any fixed nonzero integer $a$, there are infinitely many
squarefree, composite integers $n$ such that $p-a$ divides $n-1$ for all primes $p$ dividing $n$.
However, we have been unable to prove this for $p-a$ dividing $n-b$, for $b$ other than $0$ or $1$.
Such questions have significance for variants of pseudoprime tests, such as the Lucas probable prime
test (see [PSW], [Wi]), strong Fibonacci pseudoprimes (see [LMO]) and elliptic pseudoprimes (see
[GP]).
\end{quote}

We use the following terminology, which Wright \cite[p.~2]{W26} attributes to Zheng \cite{Zhe}.

\begin{definition}\label{def:ab}
Let $a$ and $b$ be integers. An \emph{$(a,b)$-Carmichael number} is a squarefree composite integer
$n>1$ with $n\neq b$ such that $p-a$ divides $n-b$ for every prime $p$ dividing $n$. For $T\ge 1$ we
write $C_{a,b}(T)$ for the number of $(a,b)$-Carmichael numbers $n\le T$, and $\Cc_{a,b}(T)$ for the
number of those that are prime to $b$.
\end{definition}

Here $0$ divides only $0$; so no prime factor of an $(a,b)$-Carmichael number is equal to $a$,
because $p=a$ would force $n=b$. Carmichael numbers are the $(1,1)$-Carmichael numbers, and the
$(-1,-1)$-Carmichael numbers are the Lucas--Carmichael numbers.

What is known is the following. For $b=1$ the remark quoted above asserts infinitude for every
$a\neq 0$, and Zheng \cite{Zhe} treats $(a,b)=(-1,1)$. For $a=b=-1$, infinitude was proved by
Ekstrom, Pomerance and Thakur \cite{EPT} under a hypothesis on the least prime in an arithmetic
progression, and unconditionally by Wright \cite{W18}. For $a=b$ arbitrary, Wright \cite{W15} proved
infinitude under the hypothesis that the least prime $p\equiv c \pmod m$ is $\ll m(\log m)^{A}$ for
some constant $A$, and noted \cite[p.~3]{W15} that ``even the assumption of the Generalized Riemann
Hypothesis would only reduce this bound to $\ll c^{2+\epsilon}$'', which is not enough for his
method. The infinitude of $(a,a)$-Carmichael numbers for every $a\ne 0$ is also Conjecture~1.13 of
Bouall\`egue, Echi and Pinch \cite{BEP}, who call these numbers $a$-Korselt numbers. In \cite{W26}
Wright lists the following among the questions raised after \cite{AGP}.

\begin{quote}
\textbf{Question 2.} For any $a\neq 0$, are there infinitely many numbers $n$ such that, for all
primes $p\mid n$, $p-a\mid n-a$?

\textbf{Question 4.} For any prime $Q$ and any $a\neq\pm 1$, are there infinitely many
$(a,a)$-Carmichael numbers $n$ for which $Q\mid n$? Moreover, can one show that the number of
$(a,a)$-Carmichael numbers up to $X$ is $\gg X^{1-o(1)}$ as well?
\end{quote}

He adds that Question~4 ``is quite out of reach at present, even under the assumption of strong
conjectures'', and proves, under the hypothesis on the least prime in a progression mentioned above,
that the number of $(a,a)$-Carmichael numbers up to $X$ is at least
$X^{1-(2+o(1))\log\log\log\log X/\log\log\log X}$ \cite[Theorem~1]{W26} (he counts those for which
$\gcd(p_1-a,\dots,p_m-a)$ has a prescribed value $\nu$ prime to $a$ and of parity opposite to that
of $a$; any such $\nu$ gives the count stated). For $a\neq b$, Wright
remarks in \cite[p.~2]{W15}: ``It is not clear that our results can be pushed to cases of
$a\neq b$; this is in part because it is not clear for which cases of $a$ and $b$ one expects
infinitely many $n$.''

Larsen \cite[Section~1]{Lar} writes of the condition $p-a\mid n-b$: ``To our knowledge, the
infinitude of composite numbers with this property is an open question unless $a,b\in\{\pm1\}$
[\dots] It seems the tools of this paper should be able to resolve this question for
$a\in\{\pm1\}$ and $b\in2\Z+1$.'' Under GRH, and for $n$ prime to $b$, Theorem~\ref{thm:main}
confirms this for $a=\pm1$ and treats every $a$; we do not give an unconditional proof.

In this paper we answer these questions under the generalised Riemann hypothesis. Before stating the
results we point out why the numbers have to be counted with a coprimality condition.

\begin{remark}[Trivial families]\label{rem:trivial}
Let $a\neq 0$, let $m\ge 2$ be a squarefree integer prime to $a$, and put $b=am$ and $\Lambda=\lcm\{|r-a| : r \text{ prime},\ r\mid m\}$. Then $n=mp$ is an
$(a,b)$-Carmichael number for every prime $p\nmid m$ with $p\equiv a \pmod{\Lambda}$ and $p\ne a$.
Indeed $n-b=m(p-a)$ is divisible by $p-a$, and by $r-a$ for every prime $r\mid m$, since
$r-a$ divides $\Lambda$, which divides $p-a$. Moreover $\gcd(a,\Lambda)=1$: a prime dividing $a$ and
$r-a$ divides $r$, hence is equal to $r$, and $r\nmid a$. By Dirichlet's theorem there are infinitely
many such primes $p$, so $C_{a,am}(T)\gg_{a,m} T/\log T$, unconditionally. For instance $2p$ is a
$(1,2)$-Carmichael number for every odd prime $p$. All these numbers have $\gcd(n,b)=m\gcd(p,a)\ge m>1$.
For $a=1$ these families are in the literature: Halbeisen and Hungerb\"uhler
\cite[Theorem~3.2(a)]{HH}, who call such numbers primitive, and Chen and Kim \cite[Section~3.3]{CK}; for
general $a$ the argument is the same. They are not mentioned in the remark of \cite{AGP} quoted
above, nor, as far as we have found, in \cite{W15}, \cite{W26} or \cite{Zhe}.
\end{remark}

For this reason we count $(a,b)$-Carmichael numbers prime to $b$. For $b=a$ this is the natural
condition $\gcd(n,a)=1$, and for $b=\pm 1$ it is no condition at all.

\subsection{Results}

Throughout, \textbf{GRH} denotes the following statement: for every Dirichlet character $\chi$
(the trivial character modulo $1$ included, so that the Riemann zeta function is included),
$L(s,\chi)\neq 0$ for $\re s>1/2$. We write $\Pp(m)$ for the largest prime factor of an integer $m$
with $|m|>1$, and $\Pp(\pm 1)=1$. Put
\[
\bzero=\tfrac12 \ee^{-1/5}=0.40936\ldots,\qquad 1-\bzero=0.59063\ldots .
\]

\begin{theorem}[Classification]\label{thm:main}
Let $a$ and $b$ be non-zero integers.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $a$ is odd and $b$ is even, there is no $(a,b)$-Carmichael number prime to $b$.
\item Assume GRH. If $a$ is even or $b$ is odd, then for every $\eps>0$ there is $T_0=T_0(a,b,\eps)$
such that
\[
\Cc_{a,b}(T)\ \ge\ T^{\,1-\bzero-\eps}\qquad (T\ge T_0).
\]
In particular there are infinitely many $(a,b)$-Carmichael numbers prime to $b$, and
$\Cc_{a,b}(T)\ge T^{0.59}$ for all large $T$.
\item Assume GRH. If every prime factor of $b$ divides $a$ (for instance $b=\pm 1$ or $b=\pm a$),
then for every $\eps>0$ and all $T\ge T_0(a,b,\eps)$,
\begin{align*}
\Cc_{a,b}(T)&\ \ge\ T^{\,0.7039-\eps},\\
\Cc_{a,b}(T)&\ \ge\ T^{\,1-\frac{15}{32\sqrt{\ee}}-\eps}=T^{\,0.7156\ldots-\eps}\qquad\text{if } a>0 .
\end{align*}
\end{enumerate}
In \textup{(ii)} and \textup{(iii)} the same bounds hold for the number of $(a,b)$-Carmichael
numbers $n\le T$ prime to $2ab$.
\end{theorem}

So, under GRH, the pairs $(a,b)$ of non-zero integers for which there are infinitely many squarefree
composite $n$ prime to $b$ with $p-a\mid n-b$ for all primes $p\mid n$ are exactly those with $a$
even or $b$ odd. Part (i) is elementary. Part (iii) with $b=a$ answers Wright's Question~2 under
GRH, with a power count; Wright \cite[p.~2]{W26} records that question as answered for
$a\ne\pm1$ under his hypothesis on the least prime in a progression \cite{W15}, and for $a=-1$
unconditionally \cite{W18}; with $b=1$ it gives a count, under GRH, in the case that the remark of
Alford, Granville and Pomerance covers; and with $a=b=-1$ it gives at least $T^{0.70}$
Lucas--Carmichael numbers up to $T$. The exponents in (iii) come from the theorems of
Baker and Harman \cite{BH} and of Lichtman \cite{Lic} on shifted primes without large prime factors;
the exponent in (ii) comes from Proposition~\ref{prop:supply} below, which supplies such primes in
a prescribed residue class.

For $a=1$ the theorem can be stated in the language of generalised Carmichael numbers. For an
integer $k$ let $C_k$ be the set of squarefree integers $n>\max(k,0)$ such that $p-1$ divides $n-k$
for every prime $p\mid n$; this is the notation of Chen and Kim \cite{CK}, for whom $C_k$ is the set
of $n>\max(k,0)$ with $x^{\,n-k+1}\equiv x\pmod n$ for all integers $x$
\cite[Notation~1.6 and Corollary~2.2]{CK}, and, apart from the element $1$, which it contains when
$k\le 0$, it is the set denoted $C_{1-k}$ by Halbeisen and Hungerb\"uhler \cite{HH}, who require
$n>1$. The composite
elements of $C_k$ are the $(1,k)$-Carmichael numbers greater than $\max(k,0)$.

\begin{corollary}[Generalised Carmichael numbers]\label{cor:Ck}
Assume GRH. Let $k$ be an odd integer. Then for every $\eps>0$ and all large $T$ the set $C_k$
contains at least $T^{1-\bzero-\eps}$ composite integers $n\le T$ prime to $k$, and at least
$T^{1-15/(32\sqrt{\ee})-\eps}$ if $k=\pm1$. If $k\ne0$ is even, no composite element of $C_k$ is prime
to $k$ (this part is unconditional).
\end{corollary}

This is Theorem~\ref{thm:main} with $a=1$ and $b=k$. The set $C_{-1}$ consists of $1$, $2$, $3$
and the squarefree composite $n$ with $p-1\mid n+1$ for all primes $p\mid n$; these composite
elements form sequence A208728 of \cite{OEIS}, in whose entry T.~Ordowski asks (2017): ``Are there
infinitely many such numbers?'' Chen and Kim \cite[Section~3.4]{CK} show that $C_k$ is infinite for
squarefree $k<0$ if $C_{-1}$ has infinitely many elements in a suitable residue class (an analogue
for $C_{-1}$ of Wright's theorem \cite{W13} on Carmichael numbers in arithmetic progressions), which
they leave open, and Halbeisen and
Hungerb\"uhler \cite[p.~13]{HH} describe the case of $p-a\mid n-b$ with $b$ other than $0$ or $1$ as
open. For squarefree $k>1$ the set $C_k$ contains the family of Remark~\ref{rem:trivial}.

The exponents can be raised to $1-o(1)$ when smooth shifted primes are available at every exponent.

\begin{definition}[Supply]\label{def:supply}
Let $c\ge 1$, $a\neq 0$ and $e\ge 1$ be integers and let $0<\alpha<1$. Put
\[
N_{c,a,e}(x;\alpha)=\#\bigl\{p:\ \sqrt{x}<p\le x,\ \Pp(cp-a)\le x^{\alpha},\
\gcd(cp-a,e)=1\bigr\},
\]
where $p$ runs over primes. We say that $S(c,a,e;\alpha)$ holds if
$N_{c,a,e}(x;\alpha)\ge x^{1-o(1)}$ as $x\to\infty$.
\end{definition}

\begin{theorem}[Counts under a supply hypothesis]\label{thm:supplycount}
Assume GRH. Let $a$ and $b$ be non-zero integers and $0<\alpha<1/2$, and suppose that
$S(1,a,|b|;\alpha)$ holds. Then $\Cc_{a,b}(T)\ge T^{1-\alpha-o(1)}$ as $T\to\infty$. In particular,
if $S(1,a,|b|;\alpha)$ holds for every $\alpha>0$, then $\Cc_{a,b}(T)\ge T^{1-o(1)}$.
\end{theorem}

The hypothesis $S(1,a,|b|;\alpha)$ can hold only if $a$ is even or $b$ is odd (otherwise
$\gcd(p-a,b)$ is even for every odd prime $p$). When every prime factor of $b$ divides $a$, the
condition $\gcd(p-a,b)=1$ holds for every prime $p\nmid a$, and $S(1,a,|b|;\alpha)$ is the
statement that there are $x^{1-o(1)}$ primes $p\le x$ with $\Pp(p-a)\le x^{\alpha}$.
Remark~\ref{rem:everyexp} lists the cases in which this is asserted in the literature, or follows
from it, for every $\alpha>0$: the shifts $a=\pm 1$ (\cite{OAI}, \cite{LZ}), which give
$C_{-1,-1}(T)\ge T^{1-o(1)}$ for Lucas--Carmichael numbers under GRH and \cite[Theorem~1.4]{LZ}, which Li and Zhuang state
assuming the argument of \cite{OAI};
and every shift $a$, by a deduction of ours from Theorem~3 of Hughes \cite{Hug} that we do not
reproduce and that has not been refereed; with it Theorem~\ref{thm:supplycount} gives
$\Cc_{a,a}(T)\ge T^{1-o(1)}$ under GRH, the count of the second half of Wright's Question~4 read
as a count of all $(a,a)$-Carmichael numbers; Wright's Theorem~1 \cite{W26} gives such a count
under his hypothesis on the least prime in a progression. None of \cite{OAI}, \cite{LZ},
\cite{Hug} is refereed.

Next we prescribe a factor.

\begin{theorem}[Prescribed factors]\label{thm:factor}
Let $a$ and $b$ be non-zero integers with $a$ even or $b$ odd, and let $m_0\ge 1$ be a squarefree
integer. Consider the following statements.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $m_0$ divides some $(a,b)$-Carmichael number prime to $b$.
\item $m_0$ is odd and prime to $b$, and $\gcd(\ell-a,\,b\,m_0)=1$ for every prime $\ell$ dividing
$m_0$.
\item For every $\eps>0$ and all $T\ge T_0(a,b,m_0,\eps)$, at least $T^{1-\bzero-\eps}$ of the
$(a,b)$-Carmichael numbers $n\le T$ prime to $b$ are divisible by $m_0$.
\end{enumerate}
Then \textup{(i)} implies \textup{(ii)}, and \textup{(iii)} implies \textup{(i)}. Under GRH,
\textup{(ii)} implies \textup{(iii)}.
\end{theorem}

\begin{corollary}[Wright's Question~4, first half]\label{cor:Q4}
Assume GRH. Let $a\neq 0$ be an integer and let $Q$ be an odd prime not dividing $a$. Then for every
$\eps>0$ and all large $T$ there are at least $T^{1-\bzero-\eps}$ $(a,a)$-Carmichael numbers
$n\le T$ with $\gcd(n,a)=1$ and $Q\mid n$. No $(a,a)$-Carmichael number prime to $a$ is even.
\end{corollary}

Proposition~\ref{prop:Qdividesa} treats the primes $Q$ dividing $a$, and completes the answer to the
first half of Wright's Question~4: under GRH, a prime $Q$ divides infinitely many
$(a,a)$-Carmichael numbers if and only if $Q\ne a$ and ($Q$ is odd or $a$ is even). The second half
of that question, the count $X^{1-o(1)}$, is covered by Theorem~\ref{thm:supplycount}, under its
supply hypothesis only (for the count of all $(a,a)$-Carmichael numbers; Wright
\cite[Theorem~1]{W26} gives it under the least-prime hypothesis). For $a=b=1$, that every odd prime divides infinitely many Carmichael numbers
is a theorem of Larsen \cite{Lar}, proved unconditionally (it is Question~1 of \cite{W26}; the
question goes back to \cite[p.~708]{AGP}); see also Padhi \cite{Pad}, discussed below.

Finally, the same proof applies to rational bases. Following Ghanmi \cite{Gha}, for a rational
number $\alpha=\alpha_1/\alpha_2$ in lowest terms with $\alpha_2\ge 1$, an integer $N>1$ is an
\emph{$\alpha$-Korselt number} if $N\ne\alpha$ and $\alpha_2p-\alpha_1$ divides
$\alpha_2N-\alpha_1$ for every prime $p$ dividing $N$. For $\alpha_2=1$ these are the
$\alpha$-Korselt numbers of \cite{BEP}. Ghanmi \cite{Gha} proved that every non-zero rational
$\alpha$ is a Korselt base of infinitely many prime powers; Theorem~\ref{thm:rational} concerns
squarefree composite $N$.

\begin{theorem}[Rational Korselt bases]\label{thm:rational}
Assume GRH. Let $\alpha=\alpha_1/\alpha_2$ with coprime integers $\alpha_1\neq 0$ and
$\alpha_2\ge 2$. For every $\eps>0$ and all $T\ge T_0(\alpha,\eps)$ there are at least
$T^{1-\bzero-\eps}$ squarefree composite $\alpha$-Korselt numbers $N\le T$ prime to
$\alpha_1\alpha_2$.
\end{theorem}

\subsection{Method and credits}

The proofs of all these statements have the same three steps.

\emph{A supply of primes.} One needs many primes $p\le x$ such that $p-a$ has no prime factor above
$x^{\alpha}$, for some $\alpha<1/2$. To reach the residue $b$ the numbers $p-a$ must moreover be
prime to $b$ (Lemma~\ref{lem:forced} shows that this is forced), which is a condition on the residue
of $p$ modulo the odd primes dividing $b$ and not $a$. Smooth values of $p-1$ in a residue
class are in print for exponents $\alpha>1/2$ in every class (Matom\"aki \cite[Lemma~2]{Mat};
Wright \cite[Lemma~2.1]{W13} reproduces her argument for the class $-1$ modulo $4\varphi(M)$), and
for $\alpha>15/(32\sqrt{\ee})$ in the classes $p\equiv1\pmod d$,
$d$ fixed, where Jha, Nath and Tron \cite[Theorem~5.1]{JNT} build the modulus into Lichtman's
argument; Matom\"aki remarks that she does not attempt to generalise the results below $1/2$
(which are for all primes, with no class) to her needs. In Section~\ref{sec:supply} we prove
that for every exponent $\alpha>\bzero$, every form $cp-a$ with $\gcd(a,c)=1$ and every reduced
residue class there
are $x^{1-o(1)}$ such primes (Proposition~\ref{prop:supply}). The proof is unconditional; it uses
Friedlander's device \cite{Fri}, as described in \cite{BH} and \cite{Lic}, with the
Brun--Titchmarsh inequality in place of estimates for primes in progressions to moduli beyond
$x^{1/2}$. The latter estimates are for a fixed residue, and we do not know how to extend the
stronger exponents of \cite{BH} and \cite{Lic} to the classes needed here (those making $p-a$ prime
to $b$) beyond the case treated in \cite[Theorem~5.1]{JNT}.

\emph{Equidistribution of subset products.} Let $L'$ be the least common multiple of the numbers
$p-a$ over the primes $p$ of the supply and over a few further primes. Then
$\log L'\approx x^{\alpha}$. Theorem~\ref{thm:equi} states that, under GRH, the product of a random
subset of these primes is equidistributed over the \emph{whole} group $(\Z/L'\Z)^{\times}$, up to a
factor $1\pm\frac14$. (When the primes are restricted to residue classes modulo a fixed integer
$k_0$, this holds if $L'$ is prime to $k_0$, as it is in all our applications; in general it holds
up to the residue classes modulo $\gcd(L',k_0)$.) This is the argument of Granville with Claude \cite[Section~2]{GC}, who prove
$C_{1,1}(x)=x^{1-o(1)}$, taking GRH as a theorem and a supply of smooth shifted primes from an
unrefereed OpenAI preprint \cite{OAI2}, by counting the subset products in the class $1$; they in
turn rework the
formal proof of that statement by Kohlmeyer, Kruer, Howe and Huffman \cite{KKHH}, and use ideas of
Larsen \cite{Lar23}. The decisive device of \cite{GC} is a short list of auxiliary primes (we call them correction
primes), chosen among all primes of a given size, which removes every character that is biased on
the supply. Our changes to their argument are the following: $p-1$ becomes $cp-a$; the class $1$
becomes an arbitrary class (the target enters the Fourier expansion only through a factor of
absolute value $1$); the supply and the correction primes are restricted to residue classes modulo
a fixed integer $k_0$, which costs nothing because the modulus $L'$ is prime to $k_0$; and the
character sums are estimated with a bound that is linear in the logarithm of the conductor
(Lemma~\ref{lem:grh}), which is what allows a fixed exponent $\alpha<1/2$. The credit for the
counting argument belongs to \cite{GC} and \cite{KKHH}.

\emph{Korselt's criterion in a general class.} A subset product $n\equiv b \pmod{L'}$ satisfies
$p-a\mid L'\mid n-b$ for each of its prime factors $p$. The class of $b$ must be a unit modulo
$L'$; this is the only place where the arithmetic of the pair $(a,b)$ enters, and it is the source
of the condition ``$a$ even or $b$ odd''.

\emph{Earlier constructions.} For $b=a$ the target $a$ modulo $L'$ was previously avoided by a
device of Wright \cite[p.~3 and Section~6]{W15}: one multiplies by one further prime $P\equiv a \pmod{L'}$ and
asks for a product of primes that is $\equiv 1$ modulo $P-a$. Banks and Pomerance \cite{BP} had used
a prime chosen in a progression in the same way for Carmichael numbers in arithmetic progressions.
These methods find products equal to $1$ by a theorem on zero-sum subsequences, and need the
auxiliary prime to be small, whence their hypotheses on the least prime in a progression.
Matom\"aki \cite[Lemma~6]{Mat} reaches elements other than the identity, inside a subgroup, by a
result of Baker and Schmidt. Under GRH no auxiliary prime is needed (Remark~\ref{rem:root}).
A count, under GRH, of products of primes lying in a \emph{prescribed} residue class modulo a large
modulus $Q$ was given very recently by Padhi \cite[Section~8, in particular Lemma~8.5 and the proof of
Theorem~1]{Pad}, who proves that the least Carmichael number divisible by an admissible integer $n$
is at most $n^{3+\eps}$; he steers the target with auxiliary primes. So for $a=b=1$ the idea of
aiming at a general target under GRH has a precedent in his paper. Shunia \cite[Proposition~4.1]{Shu} proves a
related statement, that subset products of suitable primes cover a subgroup of small index.
Cappello \cite{Cap} counts, under GRH and for almost all positive integers $a$, squarefree $n$ with
$p-a\mid n-a$ and $p+a\mid n+a$ for all $p\mid n$; his construction uses an auxiliary prime and
seeks the identity (``not an arbitrary target'', in his words). That two-sided problem is not
touched here. Larsen and Wright \cite{LW} construct Carmichael numbers with a prescribed number of
prime factors.

\subsection{The hypothesis}\label{ss:hyp}

Every theorem above has GRH as an explicit hypothesis, except Theorem~\ref{thm:main}(i), the last
assertions of Corollaries~\ref{cor:Ck} and~\ref{cor:Q4}, and the implications (i)$\Rightarrow$(ii)
and (iii)$\Rightarrow$(i) of Theorem~\ref{thm:factor}; these, Lemmas~\ref{lem:forced}
and~\ref{lem:factornec}, Proposition~\ref{prop:supply} and Proposition~\ref{prop:Qdividesa}(i) are
unconditional. Proofs of GRH for
Dirichlet $L$-functions formalised in the Lean proof assistant were announced in November 2026 by
Alp\"oge \cite{Alp} and in December 2026 by OpenAI (see \cite[ref.~17]{Shu}); the first is reported
to have been machine-checked by the Lean FRO and the Mathlib Initiative and by Sutherland (see the
references in \cite{Pad}). Further, \cite{GC}, \cite{Pad} and \cite{Shu} treat GRH for Dirichlet
$L$-functions as a theorem. These proofs have not been
refereed. GRH is used in this paper only through Lemma~\ref{lem:grh}.

\subsection*{Notation}

The letters $p$, $\ell$ and $\pi$ denote primes, except that $\pi(x)$ is the number of primes up to
$x$ and $\pi(x;q,j)$ the number of those congruent to $j$ modulo $q$. The letters $q$ and $r$ denote
primes in Sections~\ref{sec:engine} and~\ref{sec:count}, except $r$ in \eqref{eq:orth}, a residue
class modulo $k_0$; in Sections~\ref{sec:grh}
and~\ref{sec:supply}, $q$ is a modulus and $r$ a residue class. We write
$\varphi$ for Euler's function, $\tau(n)$ for the number of divisors of $n$, and $\log$ for the
natural logarithm. The statement $f\ge x^{1-o(1)}$ means $\liminf \log f/\log x\ge 1$.

\section{Local conditions}\label{sec:local}

\begin{lemma}[Forced conditions]\label{lem:forced}
Let $a$, $b$ be non-zero integers, let $n$ be an $(a,b)$-Carmichael number and let $p$ be a prime
factor of $n$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If a prime $\ell$ divides $p-a$ and $b$, then $\ell$ divides $n$. Hence, if $\gcd(n,b)=1$,
then $\gcd(p-a,b)=1$.
\item If a prime $\ell$ divides $p-a$ and $n$, then $\ell$ divides $b$.
\item If $a$ is odd, then $n\equiv b \pmod 2$. If $a$ is even and $b$ is odd, then $n$ is odd.
\item If $\gcd(n,b)=1$, then $a$ is even or $b$ is odd, and $n$ is odd.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) and (2): $\ell$ divides $p-a$, which divides $n-b$. (3) Since $n$ is squarefree and composite,
it has an odd prime factor $p$. If $a$ is odd, then $p-a$ is even and divides $n-b$. If $a$ is even,
$b$ is odd and $n$ is even, then $2-a$, which is even and not zero because no prime factor of $n$
equals $a$, divides the odd number $n-b$, which is impossible. (4) If $a$ is odd and $b$ is even,
then $n$ is even by (3), so $\gcd(n,b)\ge 2$. In the remaining cases $n$ is odd: by (3) if $a$ is
odd (then $b$ is odd) or if $a$ is even and $b$ is odd; and because $\gcd(n,b)=1$ if $b$ is even.
\end{proof}

Part (4) is Theorem~\ref{thm:main}(i). Part (1) shows that the condition $\gcd(p-a,b)=1$ in the
supply hypothesis of Theorem~\ref{thm:supplycount} is imposed by the problem: it holds for every
prime factor of every $(a,b)$-Carmichael number prime to $b$.

\begin{lemma}\label{lem:factornec}
Let $a$, $b$ be non-zero integers, let $n$ be an $(a,b)$-Carmichael number prime to $b$, and let
$m_0$ be a positive divisor of $n$. Then $m_0$ is odd and prime to $b$, and
$\gcd(\ell-a,b\,m_0)=1$ for every prime $\ell$ dividing $m_0$.
\end{lemma}

\begin{proof}
$m_0$ is prime to $b$ because $n$ is, and it is odd by Lemma~\ref{lem:forced}(4). Let $\ell$ be a
prime factor of $m_0$ and let $\pi$ be a prime dividing $\ell-a$. If $\pi\mid b$, then $\pi\mid n$
by Lemma~\ref{lem:forced}(1), against $\gcd(n,b)=1$. If $\pi\mid m_0$, then $\pi\mid n$, so
$\pi\mid b$ by Lemma~\ref{lem:forced}(2), and again $\gcd(n,b)>1$.
\end{proof}

\section{Sums over primes under GRH}\label{sec:grh}

For a smooth function $u$ with compact support in $(0,\infty)$ put
$\hat u(s)=\int_0^{\infty}u(v)v^{s-1}\,dv$. This is an entire function, and three integrations by
parts give
\begin{equation}\label{eq:mellindecay}
|\hat u(s)|\le C_u'(1+|s|)^{-3}\qquad (\tfrac12\le \re s\le 2).
\end{equation}

\begin{lemma}\label{lem:grh}
Assume GRH. Let $u$ be a smooth function with compact support in $(0,\infty)$. There is a constant
$C_u$ such that for every Dirichlet character $\chi$ modulo $q\ge 1$ and every $Y\ge \ee^{4}$,
\[
\Bigl|\ \sum_{p}u(p/Y)(\log p)\chi(p)\ -\ \delta_\chi\,\hat u(1)\,Y\ \Bigr|
\ \le\ C_u\,\sqrt{Y}\,(\log Y)^{2}\,\log(3q),
\]
where $\delta_\chi=1$ if $\chi$ is principal and $\delta_\chi=0$ otherwise.
\end{lemma}

The point is that the right-hand side is linear in $\log q$: the lemma will be used with
$\log q$ as large as a power of $Y$ with exponent less than $1/2$. The proof is the classical one;
we give it in full because the uniformity in $q$ matters.

\begin{proof}
\emph{Step 1: a bound for logarithmic derivatives.} We use the Borel--Carath\'eodory theorem in the
following form. Let $f$ be analytic in the disc $|z-z_0|<R$ with $f(z_0)=0$ and $\re f\le A$ there.
Then
\begin{equation}\label{eq:BC}
|f'(z)|\le \frac{8AR}{(R-|z-z_0|)^{2}}\qquad(|z-z_0|<R).
\end{equation}
Indeed, put $r=|z-z_0|$. For $|w-z|=(R-r)/2$ we have $|w-z_0|\le (R+r)/2<R$, and the
Borel--Carath\'eodory theorem \cite[Section~5.5]{Tit}, applied on discs of radius tending to $R$, gives
$|f(w)|\le 2A\cdot\frac{R+r}{2}\big/\frac{R-r}{2}\le 4AR/(R-r)$; Cauchy's estimate on the circle
$|w-z|=(R-r)/2$ gives \eqref{eq:BC}.

Let $\chi$ be a non-principal character modulo $q$, let $\tau$ be real, $z_0=2+i\tau$ and
$R=3/2$. Partial summation and $|\sum_{n\le t}\chi(n)|\le q$ give
$L(z,\chi)=z\int_1^{\infty}\bigl(\sum_{n\le t}\chi(n)\bigr)t^{-z-1}\,dt$, hence
$|L(z,\chi)|\le q|z|/\re z$, for $\re z>0$. By GRH, $L(z,\chi)\ne0$ for $\re z>1/2$ (if $\chi$ is
induced by a primitive character $\chi^{*}$, the two $L$-functions differ by finitely many factors
$1-\chi^{*}(p)p^{-z}$, which vanish only on $\re z=0$). So
$f(z)=\log L(z,\chi)-\log L(z_0,\chi)$ is analytic in the disc $|z-z_0|<3/2$. There
$|z|\le \frac72+|\tau|$ and $\re z>\frac12$, and $|L(z_0,\chi)|^{-1}\le\zeta(2)$, so
\[
\re f(z)\le \log\bigl(2q(\tfrac72+|\tau|)\bigr)+\log\zeta(2)\le 3\log\bigl(q(3+|\tau|)\bigr)=:A .
\]
For $s=\sigma+i\tau$ with $\frac12+\frac1{\log Y}\le\sigma\le 2$ we have
$R-|s-z_0|=\sigma-\frac12\ge 1/\log Y$, and \eqref{eq:BC} gives
\begin{equation}\label{eq:logder}
\Bigl|\frac{L'}{L}(\sigma+i\tau,\chi)\Bigr|\le 36\,(\log Y)^{2}\log\bigl(q(3+|\tau|)\bigr)
\qquad\bigl(\tfrac12+\tfrac1{\log Y}\le\sigma\le 2\bigr).
\end{equation}
For the zeta function put $g(z)=(z-1)\zeta(z)$, an entire function with $g(1)=1$ and, by GRH,
without zeros in $\re z>1/2$. From $\zeta(z)=\frac{z}{z-1}-z\int_1^\infty\{t\}t^{-z-1}\,dt$
$(\re z>0)$ we get $|g(z)|\le|z|+|z||z-1|/\re z\le 4(3+|\tau|)^{2}$ in the disc, and
$|g(z_0)|\ge|\zeta(2+i\tau)|\ge\zeta(2)^{-1}$. The same argument with
$f=\log g-\log g(z_0)$ and $A=4\log(3+|\tau|)$ gives
\begin{equation}\label{eq:logderzeta}
\Bigl|\frac{\zeta'}{\zeta}(\sigma+i\tau)+\frac{1}{\sigma+i\tau-1}\Bigr|\le 48\,(\log Y)^{2}\log(3+|\tau|)
\qquad\bigl(\tfrac12+\tfrac1{\log Y}\le\sigma\le 2\bigr).
\end{equation}
If $\chi_0$ is the principal character modulo $q$, then
$\frac{L'}{L}(s,\chi_0)=\frac{\zeta'}{\zeta}(s)+\sum_{p\mid q}\frac{\log p}{p^{s}-1}$, and the sum
is at most $\sum_{p\mid q}\frac{\log p}{\sqrt p-1}\le\frac52\log q$ in absolute value for
$\re s\ge\frac12$.

\emph{Step 2: the contour.} Let $\Lambda$ be the von Mangoldt function. By Mellin inversion,
\[
\sum_{n\ge1}\Lambda(n)\chi(n)u(n/Y)=\frac{1}{2\pi i}\int_{\re s=2}-\frac{L'}{L}(s,\chi)\,\hat u(s)\,Y^{s}\,ds .
\]
We move the line of integration to $\re s=\sigma_1:=\frac12+\frac1{\log Y}\le\frac34$. By
\eqref{eq:mellindecay}, \eqref{eq:logder} and \eqref{eq:logderzeta} the integrand tends to $0$ on
horizontal segments. If $\chi$ is non-principal there is no pole, and since
$Y^{\sigma_1}=\ee\sqrt Y$, \eqref{eq:mellindecay} and \eqref{eq:logder} bound the new integral by
\[
\ee\sqrt Y\cdot 36(\log Y)^{2}\,C_u'\int_{-\infty}^{\infty}\frac{\log q+\log(3+|t|)}{(1+|t|)^{3}}\,dt
\ \ll_u\ \sqrt Y(\log Y)^{2}\log(3q).
\]
If $\chi=\chi_0$ is principal, $-\frac{L'}{L}(s,\chi_0)$ has a simple pole at $s=1$ with residue
$1$, which contributes $\hat u(1)Y$, and on the new line, where $|s-1|\ge\frac14$,
\[
\Bigl|\frac{L'}{L}(s,\chi_0)\Bigr|\le 4+48(\log Y)^{2}\log(3+|t|)+\tfrac52\log q
\]
by \eqref{eq:logderzeta}; the integral is bounded as before.

\emph{Step 3: prime powers.} The terms $n=p^{j}$ with $j\ge2$ contribute at most
$\|u\|_\infty\sum_{p^{j}\le c_uY,\ j\ge 2}\log p\ll_u\sqrt Y$, where the support of $u$ is
contained in $(0,c_u]$.
\end{proof}

We fix once and for all two smooth functions $u_0,u_1:(0,\infty)\to[0,1]$ such that
\begin{align*}
u_0&=1 \text{ on } [\tfrac13,1], & \operatorname{supp}u_0&\subset[\tfrac14,2];\\
u_1&=1 \text{ on } [0.6,0.9], & \operatorname{supp}u_1&\subset[0.55,0.95].
\end{align*}
Then $\hat u_0(1)=\int u_0\le\frac74$ and $\hat u_1(1)=\int u_1\ge 0.3$. Lemma~\ref{lem:grh} gives
an absolute constant $C_1\ge1$ and an absolute $Y_0\ge \ee^{4}$ such that, under GRH, for all
$Y\ge Y_0$, all $q\ge1$, every non-principal character $\xi$ modulo $q$ and $i\in\{0,1\}$,
\begin{equation}\label{eq:G1}
\Bigl|\sum_p u_i(p/Y)(\log p)\,\xi(p)\Bigr|\le C_1\sqrt Y(\log Y)^{2}\log(3q),
\end{equation}
and
\begin{equation}\label{eq:G2}
\sum_p u_1(p/Y)\log p\ \ge\ 0.3\,Y-C_1\sqrt Y(\log Y)^{2},\qquad
 \sum_p u_0(p/Y)\log p\ \le\ 2Y.
\end{equation}

\section{Equidistribution of random subset products}\label{sec:engine}

\subsection{Setting}\label{ss:setting}

Let $X$ be a real number, $X\ge X_0$, where $X_0$ is a sufficiently large absolute constant. Let
$k_0\ge1$ be an integer and $\cA$ a non-empty subset of $(\Z/k_0\Z)^{\times}$. A prime $p$ is called
\emph{admissible} if $p\nmid k_0$ and $p \bmod k_0\in\cA$. Let $\cP$ be a set of $N$ admissible
primes in $(\sqrt X,X]$, and let $\cQ$ be the set of all admissible primes in $(0.55X,0.95X)$.
Let $D\ge X$ and $0<\eta\le\frac13$ be real numbers, and put
\[
E=\sqrt X(\log X)^{2}\log(3Dk_0),\qquad K=\frac{15X}{\eta^{2}N\log X}.
\]
We assume
\begin{equation}\label{eq:hyp}
10^{4}\,C_1\,\varphi(k_0)\,E\ \le\ \eta^{2}N .
\end{equation}
Let $\cX$ be the set of primitive Dirichlet characters $\chi$ of conductor at most $D$ such that
\[
\Bigl|\sum_{p\in\cP}\chi(p)\Bigr|\ \ge\ \eta N .
\]
We call the elements of $\cX$ \emph{exceptional}. The set $\cX$ depends on $\cP$, $D$ and $\eta$
only.

\begin{lemma}[Few exceptional characters]\label{lem:few}
Assume GRH and \eqref{eq:hyp}. Then $|\cX|\le K$.
\end{lemma}

\begin{proof}
This is \cite[(2.2)]{GC}. Let $X_j=X/3^{j}$ and let $J$ be the largest integer with
$3^{J}\le\sqrt X$. Put
\[
W(p)=\sum_{j=0}^{J}u_0(p/X_j)\,\frac{\log p}{\log(X_j/3)} .
\]
Then $W\ge0$, and $W(p)\ge1$ for every prime $p\in(\sqrt X,X]$: such a $p$ lies in
$(X_j/3,X_j]$ for one $j\le J$, where $u_0(p/X_j)=1$ and $\log p>\log(X_j/3)>0$. We have
$X_j\ge\sqrt X$ and $\log(X_j/3)\ge 0.4\log X$ for $0\le j\le J$. So by \eqref{eq:G1} and
\eqref{eq:G2}, for every non-principal character $\xi$ of modulus at most $D^{2}$,
\begin{align}
\Bigl|\sum_pW(p)\xi(p)\Bigr|&\le\sum_{j\ge0}\frac{C_1\sqrt{X_j}(\log X)^{2}\log(3D^{2})}{0.4\log X}
\le\frac{12\,C_1E}{\log X},\label{eq:Wsum}\\
\sum_pW(p)&\le\sum_{j\ge0}\frac{2X_j}{0.4\log X}\le\frac{7.5\,X}{\log X}.\label{eq:Wdiag}
\end{align}
Let $\chi_1,\dots,\chi_t$ be distinct elements of $\cX$, and
choose complex numbers $c_i$ of absolute value $1$ with $c_i\sum_{p\in\cP}\chi_i(p)\ge\eta N$. By
the Cauchy--Schwarz inequality,
\begin{align*}
(t\,\eta N)^{2}&\le\Bigl(\sum_{p\in\cP}\Bigl|\sum_ic_i\chi_i(p)\Bigr|\Bigr)^{2}
\le N\sum_{p}W(p)\Bigl|\sum_ic_i\chi_i(p)\Bigr|^{2}\\
&=N\sum_{i,i'}c_i\overline{c_{i'}}\sum_pW(p)\,\chi_i\overline{\chi_{i'}}(p).
\end{align*}
For $i=i'$ the inner sum is at most $7.5X/\log X$ by \eqref{eq:Wdiag}. For $i\ne i'$, $\chi_i\overline{\chi_{i'}}$ is a
non-principal character modulo the least common multiple of the two conductors, which is at most
$D^{2}$ (two distinct primitive characters do not induce the same character), so the inner sum is
at most $12C_1E/\log X\le\eta^{2}N/2$ in absolute value, by \eqref{eq:Wsum} and \eqref{eq:hyp}.
Hence $t^{2}\eta^{2}N\le 7.5\,tX/\log X+t^{2}\eta^{2}N/2$, that is, $t\le K$.
\end{proof}

\begin{lemma}[Correction primes]\label{lem:corr}
Assume GRH and \eqref{eq:hyp}. Let $k\ge1$ be an integer with $18k^{2}\varphi(k_0)\log X\le X$, and
let $\sim$ be a symmetric relation on $\cQ$ such that every element of $\cQ$ is related to at most
two others. Then there are distinct primes $q_1,\dots,q_k\in\cQ$, no two of them related, such that
\begin{equation}\label{eq:corr}
\sum_{\substack{\chi\in\cX\\ \mathrm{cond}(\chi)\,\nmid\,k_0}}\ \prod_{j=1}^{k}\Bigl|\frac{1+\chi(q_j)}{2}\Bigr|
\ \le\ \tfrac32\,K\,(0.71)^{k}.
\end{equation}
\end{lemma}

\begin{proof}
This is \cite[(2.3)]{GC}, with a smooth weight and with residue classes. Put
$w_1(q)=u_1(q/X)\log q$ and $W_\cA=\sum_{q\in\cQ}w_1(q)$. For a Dirichlet character $\chi$, by the
orthogonality of the characters $\psi$ modulo $k_0$,
\begin{equation}\label{eq:orth}
\sum_{q\in\cQ}w_1(q)\chi(q)=\frac{1}{\varphi(k_0)}\sum_{r\in\cA}\ \sum_{\psi\bmod k_0}\overline{\psi}(r)
\sum_{q}u_1(q/X)(\log q)\,(\chi\psi)(q).
\end{equation}
Take first $\chi$ trivial. The principal $\psi$ contributes at least
$\frac{|\cA|}{\varphi(k_0)}(0.3X-C_1E)$ by \eqref{eq:G2} (the primes dividing $k_0$ are smaller
than $0.55X$, since $\varphi(k_0)\le X^{1/2}$ by \eqref{eq:hyp}), and each of the other $\psi$ at most
$\frac{|\cA|}{\varphi(k_0)}C_1E$ in absolute value by \eqref{eq:G1}. With \eqref{eq:hyp} and
$N\le X$,
\[
W_\cA\ \ge\ \frac{|\cA|}{\varphi(k_0)}\bigl(0.3X-\varphi(k_0)C_1E\bigr)\ \ge\ 0.2999\,\frac{|\cA|}{\varphi(k_0)}\,X .
\]
Now let $\chi$ be primitive of conductor $f\le D$ with $f\nmid k_0$. Then every $\chi\psi$ in
\eqref{eq:orth} is a non-principal character modulo $fk_0\le Dk_0$: if $\chi\psi$ were principal,
$\chi$ and $\overline\psi$ would agree on the integers prime to $fk_0$ and so would be induced by
the same primitive character, whence $f\mid k_0$. By \eqref{eq:G1} and \eqref{eq:hyp},
\[
\Bigl|\sum_{q\in\cQ}w_1(q)\chi(q)\Bigr|\le|\cA|\,C_1E\le\frac{|\cA|}{\varphi(k_0)}\cdot\frac{X}{10^{4}}
\le\frac{W_\cA}{2999}.
\]
Choose $q_1,\dots,q_k$ independently at random in $\cQ$, each with the law
$\Prob[q]=w_1(q)/W_\cA$. For $|z|\le1$ we have $|\frac{1+z}{2}|^{2}\le\frac12(1+\re z)$, so for
$\chi$ as above
\[
\Ex\Bigl|\frac{1+\chi(q_j)}{2}\Bigr|^{2}\le\frac12+\frac12\,\re\frac{1}{W_\cA}\sum_{q\in\cQ}w_1(q)\chi(q)
\le 0.5002 .
\]
By independence and the Cauchy--Schwarz inequality,
$\Ex\prod_j|\frac{1+\chi(q_j)}{2}|\le(0.5002)^{k/2}\le(0.71)^{k}$, and by Lemma~\ref{lem:few} the
expectation of the left-hand side of \eqref{eq:corr} is at most $K(0.71)^{k}$. The probability that
two of the $q_j$ are equal or related is at most
\[
\binom k2\cdot 3\max_q\Prob[q]\ \le\ \frac32\,k^{2}\cdot\frac{\varphi(k_0)\log X}{0.2999\,X}\ \le\ \frac13 .
\]
Since the left-hand side of \eqref{eq:corr} is non-negative, its mean over the tuples with distinct,
pairwise unrelated entries is at most $\frac32K(0.71)^{k}$, and some such tuple does not exceed the
mean.
\end{proof}

\subsection{The theorem}

\begin{theorem}[Equidistribution]\label{thm:equi}
Assume GRH. In the setting of Section~\ref{ss:setting}, with \eqref{eq:hyp}, let $k$ and $\sim$ be as in
Lemma~\ref{lem:corr}, assume moreover that $\frac32K(0.71)^{k}\le\frac18$, and let $q_1,\dots,q_k$
be the primes given by that lemma. Let $L'$ be an integer with $1\le L'\le D$, let
$\cP'\subseteq\cP\setminus\{q_1,\dots,q_k\}$, and let $0<\rho\le\frac12$. Suppose that every prime in
$\cP'\cup\{q_1,\dots,q_k\}$ is prime to $L'$ and that
\begin{equation}\label{eq:decay}
\rho(1-\rho)\bigl(|\cP'|-\eta N-|\cP\setminus\cP'|\bigr)\ \ge\ \log(8D).
\end{equation}
Let $\mathbf B$ be a random subset of $\cP'$ containing each element independently with probability
$\rho$, let $\mathbf K$ be a random subset of $\{1,\dots,k\}$ containing each index independently
with probability $\frac12$, independent of $\mathbf B$, and put
\[
n_{\mathbf B,\mathbf K}=\prod_{p\in\mathbf B}p\ \prod_{j\in\mathbf K}q_j .
\]
Let $g_0=\gcd(L',k_0)$. Then for every integer $g$ prime to $L'$,
\begin{equation}\label{eq:equi}
\Bigl|\ \Prob\bigl[n_{\mathbf B,\mathbf K}\equiv g \!\!\pmod{L'}\bigr]
-\frac{\varphi(g_0)}{\varphi(L')}\,\Prob\bigl[n_{\mathbf B,\mathbf K}\equiv g \!\!\pmod{g_0}\bigr]\ \Bigr|
\ \le\ \frac{1}{4\varphi(L')} .
\end{equation}
In particular, if $\gcd(L',k_0)=1$, then
$\frac{3}{4\varphi(L')}\le\Prob[n_{\mathbf B,\mathbf K}\equiv g \pmod{L'}]\le\frac{5}{4\varphi(L')}$
for every $g$ prime to $L'$.
\end{theorem}

\begin{proof}
Let $H=(\Z/L'\Z)^{\times}$ and write $n=n_{\mathbf B,\mathbf K}$, which is a random element of $H$.
By the orthogonality of the characters $\vartheta$ of $H$ and by independence,
\begin{equation}\label{eq:fourier}
\begin{aligned}
\Prob[n\equiv g]&=\frac{1}{|H|}\sum_{\vartheta}\overline{\vartheta}(g)\,\Ex\vartheta(n),\\
\Ex\vartheta(n)&=\prod_{p\in\cP'}\bigl(1-\rho+\rho\vartheta(p)\bigr)\prod_{j=1}^{k}\frac{1+\vartheta(q_j)}{2}.
\end{aligned}
\end{equation}
This is \cite[(2.6)]{GC}; there $g=1$. The target $g$ enters only through the factors
$\overline\vartheta(g)$, of absolute value $1$. Each $\vartheta$ is induced by a unique primitive
character $\chi_\vartheta$, whose conductor divides $L'$ and is therefore at most $D$; the map
$\vartheta\mapsto\chi_\vartheta$ is injective, and $\vartheta(r)=\chi_\vartheta(r)$ for
$r\in\cP'\cup\{q_j\}$, because these primes are prime to $L'$. We split the characters into three
classes.

\emph{(a) The conductor of $\chi_\vartheta$ divides $k_0$.} Then it divides $g_0$, and these
$\vartheta$ are exactly the characters of $H$ that factor through the reduction
$H\to(\Z/g_0\Z)^{\times}$, which is surjective. By orthogonality on $(\Z/g_0\Z)^{\times}$ their
total contribution to the sum in \eqref{eq:fourier} is
$\varphi(g_0)\,\Prob[n\equiv g \pmod{g_0}]$.

\emph{(b) The conductor of $\chi_\vartheta$ does not divide $k_0$, and $\chi_\vartheta\notin\cX$.}
Then $|\sum_{p\in\cP}\chi_\vartheta(p)|<\eta N$, so
\[
\sum_{p\in\cP'}\bigl(1-\re\vartheta(p)\bigr)\ \ge\ |\cP'|-\eta N-|\cP\setminus\cP'| .
\]
For $|z|=1$ we have $|1-\rho+\rho z|^{2}=1-2\rho(1-\rho)(1-\re z)\le\exp(-2\rho(1-\rho)(1-\re z))$.
With \eqref{eq:decay},
\[
|\Ex\vartheta(n)|\le\exp\Bigl(-\rho(1-\rho)\sum_{p\in\cP'}\bigl(1-\re\vartheta(p)\bigr)\Bigr)\le\frac{1}{8D}\le\frac{1}{8|H|}.
\]
There are at most $|H|$ such $\vartheta$; their total contribution is at most $\frac18$ in absolute
value.

\emph{(c) The conductor of $\chi_\vartheta$ does not divide $k_0$, and $\chi_\vartheta\in\cX$.} Then
$|\Ex\vartheta(n)|\le\prod_j|\frac{1+\chi_\vartheta(q_j)}{2}|$, and by \eqref{eq:corr} and the
injectivity of $\vartheta\mapsto\chi_\vartheta$ the total contribution of these characters is at
most $\frac32K(0.71)^{k}\le\frac18$.

Dividing by $|H|=\varphi(L')$ we obtain \eqref{eq:equi}.
\end{proof}

\begin{remark}[Which characters can obstruct a target]\label{rem:obstruct}
A character of $H$ can prevent the subset products from reaching a class $g$ only if it is far from
equidistributed on the primes one is allowed to use. A character may well be biased on the
supply $\cP$; such characters are in $\cX$, and they are removed by the correction primes, because
the correction primes are drawn from \emph{all} admissible primes of size $X$, on which, under GRH,
every character of conductor not dividing $k_0$ has a small mean. What remains is class (a) of the
proof: the characters of conductor dividing $\gcd(L',k_0)$, which are functions of the residue
classes modulo $k_0$ of the primes used. They are accounted for exactly in \eqref{eq:equi}. In all
applications in this paper $\gcd(L',k_0)=1$, so that there is no obstruction at all.
\end{remark}

\section{The counting proposition}\label{sec:count}

\begin{proposition}\label{prop:count}
Assume GRH. Let $c\ge1$, $a\ne0$, $u\neq 0$ and $v\neq0$ be integers, let $M_0\ge1$ be an integer
prime to $uv$, let $B_0\ge 1$, and let $0<\alpha<\frac12$. Suppose that $S(c,a,|uv|;\alpha)$ holds.
For $T\ge1$ let $\cN(T)$ be the set of squarefree integers $n\le T$ with at least two prime factors
such that every prime factor $p$ of $n$ satisfies
\[
p>B_0,\qquad \gcd(cp-a,uv)=1,\qquad vn\equiv u \pmod{\lcm(M_0,\,cp-a)} .
\]
Then $|\cN(T)|\ge T^{1-\alpha-o(1)}$ as $T\to\infty$.
\end{proposition}

\begin{proof}
Let $k_0$ be the product of the primes dividing $uv$ and
$\cA=\{t\in(\Z/k_0\Z)^{\times}:\gcd(ct-a,k_0)=1\}$. A prime $p\nmid k_0$ is admissible in the sense
of Section~\ref{ss:setting} if and only if $\gcd(cp-a,uv)=1$. Since $S(c,a,|uv|;\alpha)$ holds, $\cA$ is
not empty. All constants below may depend on $c,a,u,v,M_0,B_0,\alpha$.

\emph{Step 1: the supply.} Let $x$ be large, $\lambda=\log x$ and $y=x^{\alpha}$. Let $\cP$ be the
set of primes counted by $N_{c,a,|uv|}(x;\alpha)$ and $N=|\cP|$; then $N=x^{1-\eps(x)}$ with
$\eps(x)\to0$. For large $x$ every $p\in\cP$ exceeds $\max(y,B_0,|a|,c,k_0,M_0)$, so $p$ is
admissible and $cp-a>0$. Let $L=\lcm\{cp-a:p\in\cP\}$. Every prime power dividing $L$ is at most
$cx+|a|$ and is a power of a prime $\le y$, so $\log L\le\pi(y)\log(cx+|a|)\le 2y/\alpha$.

\emph{Step 2: parameters.} We apply Section~\ref{sec:engine} with $X=x$, $\eta=\frac13$, and
\[
K=\frac{135\,x}{N\log x}\le 135\,x^{\eps(x)},\qquad k=\lceil 3\log(12K)\rceil,\qquad
D=M_0\,L\,(cx+|a|)^{k} .
\]
Here $K\ge135/1.3>1$, because $N\le\pi(x)\le1.3\,x/\log x$, so that $k\ge1$. Moreover
$k=o(\lambda)$, $\log D\le 3y/\alpha$, and $\frac32K(0.71)^{k}\le\frac18$ because
$(0.71)^{3}<\ee^{-1}$. Hypothesis \eqref{eq:hyp} holds for large $x$: its left-hand side is
$O(x^{1/2+\alpha}\lambda^{2})$, and $\alpha<\frac12$. Also $18k^{2}\varphi(k_0)\log x\le x$.
On $\cQ$ we define $q\sim q'$ if $q\ne q'$ and ($q'\mid cq-a$ or $q\mid cq'-a$). Every $q\in\cQ$ is
related to at most two others: $cq-a<(0.55x)^{2}$ has at most one prime factor above $0.55x$, and
the primes $q'\in(0.55x,0.95x)$ with $cq'\equiv a\pmod q$ lie in one residue class modulo
$q>0.55x$ and in an interval of length $0.4x$. Let $q_1,\dots,q_k$ be the primes given by
Lemma~\ref{lem:corr}, and put
\begin{align*}
L'&=\lcm\bigl(M_0,\ L,\ cq_1-a,\dots,cq_k-a\bigr)\le D,\\
\cP'&=\{p\in\cP:\ p\notin\{q_1,\dots,q_k\},\ p\nmid cq_j-a \text{ for all } j\}.
\end{align*}
Each $cq_j-a<x^{3/2}$ has at most two prime factors above $\sqrt x$, so
$n':=|\cP'|\ge N-3k$.

\emph{Step 3: arithmetic.} (a) Every $r\in\cP'\cup\{q_1,\dots,q_k\}$ is prime to $L'$: $r>M_0$;
$r>y$, and all prime factors of $L$ are $\le y$; $r\nmid cq_j-a$ for $r\in\cP'$ by definition, for
$r=q_i$ with $i\neq j$ because $q_i\not\sim q_j$, and for $r=q_j$ because $q_j\nmid a$.
(b) $\gcd(L',uv)=1$: $M_0$ is prime to $uv$ by hypothesis, and $cr-a$ is prime to $uv$ for every
admissible prime $r$. Hence $\gcd(L',k_0)=1$, and $u$ and $v$ are units modulo $L'$. Let $g$ be an
integer with $vg\equiv u\pmod{L'}$.
(c) For $B\subseteq\cP'$ and $\mathrm{K}\subseteq\{1,\dots,k\}$ put
$n_{B,\mathrm K}=\prod_{p\in B}p\prod_{j\in\mathrm K}q_j$. If $|B|\ge2$ and
$n_{B,\mathrm K}\equiv g\pmod{L'}$, then $n_{B,\mathrm K}\in\cN(T)$ for every
$T\ge n_{B,\mathrm K}$: it is squarefree, because $\cP'$ and $\{q_j\}$ are disjoint; its prime
factors $r$ exceed $B_0$ and are admissible; and $v\,n_{B,\mathrm K}\equiv u$ modulo $L'$, which is
a multiple of $M_0$ and of $cr-a$. Distinct pairs $(B,\mathrm K)$ give distinct integers.

\emph{Step 4: the count.} Let $m=\lceil y\lambda\rceil$, $\rho=m/n'$ and $\delta=\lambda^{-1/3}$.
For large $x$ we have $\rho\le\frac12$ and $n'-\frac N3-3k\ge\frac{n'}2$, so the left-hand side of
\eqref{eq:decay} is at least $m/4\ge y\lambda/4\ge\log(8D)$. Theorem~\ref{thm:equi}, with
$\gcd(L',k_0)=1$, gives
\[
\Prob\bigl[n_{\mathbf B,\mathbf K}\equiv g\!\!\pmod{L'}\bigr]\ \ge\ \frac{3}{4\varphi(L')} .
\]
The Chernoff bounds \cite[Chapter~4]{MU} give
$\Prob\bigl[\,\bigl||\mathbf B|-m\bigr|>\delta m\bigr]\le2\exp(-\delta^{2}m/3)\le
2\exp(-y\lambda^{1/3}/3)\le\frac{1}{4D}$. Hence the event
\[
\cE=\bigl\{n_{\mathbf B,\mathbf K}\equiv g\!\!\pmod{L'}\ \text{ and }\ (1-\delta)m\le|\mathbf B|\le(1+\delta)m\bigr\}
\]
has probability at least $\frac{1}{2\varphi(L')}\ge\frac{1}{2D}$. A single pair $(B,\mathrm K)$
with $|B|\ge(1-\delta)m$ has probability
$\rho^{|B|}(1-\rho)^{n'-|B|}2^{-k}\le(m/n')^{(1-\delta)m}2^{-k}$. So the number of pairs in $\cE$ is
at least
\begin{equation}\label{eq:countpairs}
\frac{2^{k}}{2\varphi(L')}\Bigl(\frac{n'}{m}\Bigr)^{(1-\delta)m}\ \ge\ \frac1{2D}\Bigl(\frac{n'}{m}\Bigr)^{(1-\delta)m}.
\end{equation}
For these pairs $|B|\ge(1-\delta)m\ge2$ and $n_{B,\mathrm K}\le x^{(1+\delta)m+k}\le T(x)$, where
$T(x):=x^{(1+2\delta)m}$ (note $k\le\delta m$). Since
$\log(n'/m)\ge(1-\eps(x))\lambda-\alpha\lambda-2\log\lambda$ and $\log(2D)=O(y)=o(m\lambda)$, Step~3(c)
and \eqref{eq:countpairs} give
\[
\log|\cN(T(x))|\ \ge\ (1-\alpha-o(1))\,m\lambda=(1-\alpha-o(1))\log T(x)\qquad(x\to\infty).
\]

\emph{Step 5: all large $T$.} Put $\tau^{+}(x)=(1+2\lambda^{-1/3})(x^{\alpha}\lambda+1)\lambda$, a
continuous increasing function of $x$ with $\log T(x)\le\tau^{+}(x)$ and
$\log T(x)\ge(1-o(1))\tau^{+}(x)$. Given a large $T$, choose $x$ with $\tau^{+}(x)=\log T$. Then
$T(x)\le T$ and $|\cN(T)|\ge|\cN(T(x))|\ge T(x)^{1-\alpha-o(1)}=T^{1-\alpha-o(1)}$.
\end{proof}

\begin{remark}\label{rem:primefactors}
The integers produced in the proof have at least $(1-\delta)m\ge x^{\alpha}$ prime factors, all
greater than $\sqrt x$, where $\log T\le 2x^{\alpha}(\log x)^{2}$; so they have at least
$(\log T)^{1-o(1)}$ prime factors.
\end{remark}

\section{Supplies of smooth shifted primes}\label{sec:supply}

\subsection{Published supplies}

Baker and Harman \cite[Theorem~1]{BH} proved: for a fixed non-zero integer $a$ there are an absolute
constant $C_{\mathrm{BH}}$ and $x_0(a)$ such that, for $x\ge x_0(a)$ and $y\ge x^{0.2961}$,
\begin{equation}\label{eq:BH}
\#\{p \text{ prime}: a<p\le x,\ \Pp(p-a)\le y\}\ >\ \frac{x}{(\log x)^{C_{\mathrm{BH}}}} .
\end{equation}
Lichtman \cite[Theorem~1.1]{Lic} proved: for a fixed non-zero integer $a$ and
$\beta>15/(32\sqrt{\ee})=0.2843\ldots$ there is $C\ge1$ such that
\begin{equation}\label{eq:Lic}
\#\{p \text{ prime}: x<p\le2x,\ \Pp(p-a)\le x^{\beta}\}\ \gg\ \frac{x}{(\log x)^{C}} .
\end{equation}
Both lose a power of $\log x$ against the number of all primes; this is harmless here. The proof of
\eqref{eq:Lic} is written with the convention that $a$ is a fixed positive integer
\cite[Section~4]{Lic}, so we use \eqref{eq:Lic} for $a>0$ only.

\begin{lemma}\label{lem:published}
Let $a\ne0$ and $e\ge 1$ be integers such that every prime factor of $e$ divides $a$. Then
$S(1,a,e;\alpha)$ holds for every $\alpha\ge0.2961$, and for every $\alpha>15/(32\sqrt{\ee})$ if $a>0$.
\end{lemma}

\begin{proof}
If $p>|a|$ is prime and $\pi$ is a prime dividing $p-a$ and $e$, then $\pi\mid a$, so $\pi\mid p$,
which is impossible. So the condition $\gcd(p-a,e)=1$ holds for all primes $p>|a|$. By
\eqref{eq:BH} with $y=x^{\alpha}$, $N_{1,a,e}(x;\alpha)\ge x(\log x)^{-C_{\mathrm{BH}}}-\sqrt x$. By
\eqref{eq:Lic} with $x/2$ in place of $x$ and $\beta\le\alpha$, $N_{1,a,e}(x;\alpha)\gg x(\log x)^{-C}$
if $a>0$.
\end{proof}

\subsection{A supply in a residue class}

\begin{proposition}\label{prop:supply}
Let $c\ge1$ and $a\ne0$ be coprime integers, let $k_1\ge1$ and let $r$ be an integer prime to $k_1$. Let
$\beta>\bzero=\frac12\ee^{-1/5}$. Then, as $x\to\infty$,
\[
\#\bigl\{p \text{ prime}:\ x<p\le2x,\ p\equiv r \!\!\pmod{k_1},\ \Pp(cp-a)\le x^{\beta}\bigr\}\ \ge\ x^{1-o(1)} .
\]
\end{proposition}

For $c=1$, $a=1$ and exponents $\beta>\frac12$ this is Lemma~2 of Matom\"aki \cite{Mat}, with a
positive proportion of the primes in the class. The proof below follows the method that Friedlander
\cite{Fri} introduced for $k_1=1$, in the form described in \cite[Section~1]{BH} and \cite[Section~3]{Lic}: one
counts representations $cp-a=mn$ with $m$ slightly below $x^{1/2}$, and removes those in which $m$
or $n$ has a prime factor above $x^{\beta}$. For the factor $m$ this is done with the
Bombieri--Vinogradov theorem, which is uniform in the residue class. For the factor $n$, of size
slightly above $x^{1/2}$, Friedlander, Baker--Harman and Lichtman use estimates for primes in
progressions to moduli beyond $x^{1/2}$, which need a fixed residue; we use the Brun--Titchmarsh
inequality instead, which is uniform in the residue class and loses a factor $4$. This is why the
exponent $\bzero$ is weaker than those in \eqref{eq:BH} and \eqref{eq:Lic}, and why the residue class
modulo $k_1$ costs nothing. (For the classes $p\equiv1\pmod d$ and the shift $1$, Jha, Nath and Tron
\cite[Theorem~5.1]{JNT} keep Lichtman's exponent.)

We use three standard results.

\emph{The Bombieri--Vinogradov theorem} \cite[Chapter~28]{Dav}: for every $A>0$ there is
$B=B(A)>0$ such that
\begin{equation}\label{eq:BV}
\sum_{q\le x^{1/2}(\log x)^{-B}}\ \max_{2\le y\le x}\ \max_{\gcd(j,q)=1}\ \Bigl|\pi(y;q,j)-\frac{\li(y)}{\varphi(q)}\Bigr|
\ \ll_A\ \frac{x}{(\log x)^{A}} .
\end{equation}
(In \cite{Dav} this is stated for $\psi(y;q,j)$; the form with $\pi$ follows by partial summation.)

\emph{The Brun--Titchmarsh inequality} of Montgomery and Vaughan \cite[Theorem~2]{MV}: for
$1\le q<z$, $\gcd(j,q)=1$ and $t\ge0$,
\begin{equation}\label{eq:BT}
\pi(t+z;q,j)-\pi(t;q,j)\ \le\ \frac{2z}{\varphi(q)\log(z/q)} .
\end{equation}

\emph{The divisor bound} \cite[Theorem~317]{HW}: $\tau(n)\le\exp(O(\log n/\log\log n))$.

\begin{lemma}\label{lem:phimean}
Let $w\ge1$ be an integer. There are $\kappa_w>0$ and $\gamma_w$ such that for $t\ge1$
\[
\sum_{\substack{n\le t\\ \gcd(n,w)=1}}\frac{1}{\varphi(n)}=\kappa_w\log t+\gamma_w+O_w(t^{-1/2}).
\]
\end{lemma}

\begin{proof}
Let $\theta_w$ be the multiplicative function supported on squarefree integers with
$\theta_w(\pi)=1/(\pi-1)$ for primes $\pi\nmid w$ and $\theta_w(\pi)=-1$ for primes $\pi\mid w$.
Then $\sum_{d\mid n}\theta_w(d)$ equals $n/\varphi(n)$ if $\gcd(n,w)=1$ and $0$ otherwise, and
$\sum_d|\theta_w(d)|d^{-1/4}<\infty$. Hence
\[
\sum_{\substack{n\le t\\ \gcd(n,w)=1}}\frac{n}{\varphi(n)}=\sum_{d\le t}\theta_w(d)\Bigl\lfloor\frac td\Bigr\rfloor
=\kappa_wt+O_w(t^{1/4}),
\]
where
\[
\kappa_w=\sum_d\frac{\theta_w(d)}{d}=\prod_{\pi\mid w}\Bigl(1-\frac1\pi\Bigr)\prod_{\pi\nmid w}\Bigl(1+\frac{1}{\pi(\pi-1)}\Bigr)>0,
\]
and the lemma follows by partial summation.
\end{proof}

For the rest of this section we fix $c$, $a$, $k_1$, $r$ as in Proposition~\ref{prop:supply}, and put
\[
F(p)=cp-a,\qquad w=|ac|,\qquad g_1=\gcd(cr-a,k_1),
\]
\[
h(d)=\begin{cases}1/\varphi(\lcm(d,k_1)) & \text{if } \gcd(d,w)=1 \text{ and } \gcd(d,k_1)\mid g_1,\\
0 & \text{otherwise.}\end{cases}
\]

\begin{lemma}\label{lem:h}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $d\ge1$. The primes $p>|a|+c+k_1$ with $p\equiv r\pmod{k_1}$ and $d\mid F(p)$ lie in a single
reduced residue class modulo $\lcm(d,k_1)$ if $h(d)>0$; there are none if $h(d)=0$.
\item There are $\kappa>0$ and $\gamma$ such that $H(t):=\sum_{d\le t}h(d)=\kappa\log t+\gamma+O(t^{-1/3})$
for $t\ge1$.
\item $h(\pi d)\le h(d)/(\pi-1)$ for every $d\ge1$ and every prime $\pi\nmid wk_1$.
\item There is $C_h$ with $\sum_{t<d\le5t}h(d)\le C_h$ for every $t>0$.
\item If $1\le U<U'$ and $z:[U,U']\to\R$ is continuous of bounded variation $V(z)$, then
\[
\sum_{U<n\le U'}z(n)h(n)=\kappa\int_U^{U'}z(t)\,\frac{dt}{t}+O\bigl((\sup|z|+V(z))\,U^{-1/3}\bigr).
\]
\end{enumerate}
The constants depend on $c$, $a$, $k_1$, $r$ only.
\end{lemma}

\begin{proof}
(a) Let $p>|a|+c+k_1$ be a prime with $p\equiv r\pmod{k_1}$ and $d\mid F(p)$. A prime dividing $d$ and $c$
divides $a$, against $\gcd(a,c)=1$; a prime dividing $d$ and $a$ divides $cp$, hence $p$, against
$p>|a|$. So $\gcd(d,w)=1$. Also $F(p)\equiv cr-a$ modulo $\gcd(d,k_1)$, so $\gcd(d,k_1)$ divides
$cr-a$, hence $g_1$. So there is no such prime when $h(d)=0$. If $h(d)>0$, then $c$ and $a$ are units
modulo $d$, the condition $d\mid F(p)$ is $p\equiv a\bar c\pmod d$, and it is compatible with
$p\equiv r\pmod{k_1}$ because $\gcd(d,k_1)$ divides $cr-a$; the two conditions define one residue class
modulo $\lcm(d,k_1)$, which is reduced.

(b) Write $d=d_1d_2$, where every prime factor of $d_1$ divides $k_1$ and $\gcd(d_2,k_1)=1$. Then
$h(d)=h(d_1)/\varphi(d_2)$ if $\gcd(d_2,w)=1$, and $h(d)=0$ otherwise. If $h(d_1)>0$, then
$\lcm(d_1,k_1)$ has the same prime factors as $k_1$, so
$\varphi(\lcm(d_1,k_1))=\varphi(k_1)d_1/\gcd(d_1,k_1)\ge\varphi(k_1)d_1/g_1$ and $h(d_1)\le g_1/(\varphi(k_1)d_1)$.
The integers $d_1$ composed of primes dividing $k_1$ satisfy $\sum d_1^{-1/2}<\infty$. By
Lemma~\ref{lem:phimean} with $wk_1$ in place of $w$,
\[
H(t)=\sum_{d_1\le t}h(d_1)\Bigl(\kappa_{wk_1}\log\frac{t}{d_1}+\gamma_{wk_1}+O\bigl((d_1/t)^{1/2}\bigr)\Bigr)
=\kappa\log t+\gamma+O(t^{-1/3}),
\]
with $\kappa=\kappa_{wk_1}\sum_{d_1}h(d_1)\ge\kappa_{wk_1}h(1)>0$.

(c) Since $\pi\nmid wk_1$, the two side conditions are the same for $\pi d$ and $d$, and
$\varphi(\lcm(\pi d,k_1))\ge(\pi-1)\varphi(\lcm(d,k_1))$.

(d) For $t\ge1$ this follows from (b); for $t<1$ the sum has at most four terms, each at most $1$.

(e) This is partial summation with (b).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:supply}]
The count is non-decreasing in $\beta$, so we may assume $\bzero<\beta<\frac12$. Let $x$ be large,
$\lambda=\log x$ and $\Pi=\li(2x)-\li(x)\sim x/\lambda$. Fix $A=2$, let $B=B(A)$ be as in
\eqref{eq:BV}, and put
\[
M_1=\frac{x^{1/2}\lambda^{-B}}{2k_1},\qquad I=(M_1,2M_1],
\]
\[
\mathsf N=\#\bigl\{(p,m):\ x<p\le2x,\ p\equiv r\!\!\!\pmod{k_1},\ m\in I,\ m\mid F(p)\bigr\}.
\]
All primes $p>x$ exceed $|a|+c+k_1$, and $F(p)\in(cx-a,2cx-a]$.

\emph{Step 1: the main count.} For fixed $m$, by Lemma~\ref{lem:h}(a) the primes counted lie in one
reduced class modulo $\lcm(m,k_1)\le2k_1M_1\le(2x)^{1/2}(\log2x)^{-B}$, or there are none and $h(m)=0$.
A given modulus arises from at most $\tau(k_1)$ values of $m$. By \eqref{eq:BV} at $2x$ and
Lemma~\ref{lem:h}(b),
\begin{equation}\label{eq:N}
\mathsf N=\Pi\sum_{m\in I}h(m)+O(x\lambda^{-2})=(\kappa\log2+o(1))\,\Pi .
\end{equation}

\emph{Step 2: bad pairs.} Call a pair $(p,m)$ counted by $\mathsf N$ \emph{bad} if
$\Pp(F(p))>x^{\beta}$, and \emph{good} otherwise. Write $n=F(p)/m$; then
\[
n\in J:=\Bigl(\frac{cx-a}{2M_1},\ \frac{2cx-a}{M_1}\Bigr),\qquad\text{so } n\asymp x^{1/2}\lambda^{B}.
\]
In a bad pair, some prime $p_0>x^{\beta}$ divides $m$ or $n$. Since $\beta>\frac14$, both $m$ and
$n$ are less than $x^{2\beta}$ for large $x$, so each of them has at most one prime factor above
$x^{\beta}$. So the number of bad pairs is at most $\mathsf N_1+\mathsf N_2$,
where $\mathsf N_1$ counts the pairs in which $m$ has a prime factor $p_0>x^{\beta}$ and
$\mathsf N_2$ those in which $n$ has one. Fix small $\eps,\eps'>0$.

\emph{Step 3: the bound for $\mathsf N_1$.} As in Step~1, and then by Lemma~\ref{lem:h}(c) (note
$p_0>x^{\beta}>wk_1$),
\begin{align*}
\mathsf N_1&=\Pi\sum_{x^{\beta}<p_0\le2M_1}\ \sum_{m':\,p_0m'\in I}h(p_0m')+O(x\lambda^{-2})\\
&\le\Pi\sum_{x^{\beta}<p_0\le2M_1}\frac{1}{p_0-1}\sum_{M_1/p_0<m'\le2M_1/p_0}h(m')+O(x\lambda^{-2}).
\end{align*}
For $p_0\le M_1x^{-\eps'}$ the inner sum is $\kappa\log2+o(1)$ by Lemma~\ref{lem:h}(b); for
$M_1x^{-\eps'}<p_0\le2M_1$ it is at most $C_h$, and $\sum1/(p_0-1)$ over these primes is
$O(\eps')+o(1)$ by Mertens' theorem. Also
$\sum_{x^{\beta}<p_0\le2M_1}\frac1{p_0-1}=\log\frac{1}{2\beta}+o(1)$. With \eqref{eq:N},
\begin{equation}\label{eq:N1}
\mathsf N_1\le\Bigl(\log\frac{1}{2\beta}+O(\eps')+o(1)\Bigr)\mathsf N .
\end{equation}

\emph{Step 4: the bound for $\mathsf N_2$.} The map $(p,m)\mapsto(p,n)$ is a bijection from the
pairs counted by $\mathsf N$ onto the pairs $(p,n)$ with $x<p\le2x$, $p\equiv r\pmod{k_1}$,
$n\mid F(p)$ and $F(p)/n\in I$. For fixed $n$, the last condition confines $p$ to the interval
$\bigl((nM_1+a)/c,(2nM_1+a)/c\bigr]$; let $z_n\le x$ be the length of its intersection with
$(x,2x]$. By Lemma~\ref{lem:h}(a) the primes $p$ in question lie in one reduced class modulo
$\lcm(n,k_1)$, or there are none and $h(n)=0$.

The $n\in J$ with $z_n\le x^{1-\eps}$ lie in two intervals of length $O(x^{1-\eps}/M_1)$ at the two
ends of $J$. For each of them the number of $p$ is at most $z_n/n+1$, and their total is
$O(x^{1-2\eps}+x^{1/2}\lambda^{B})=o(x/\lambda)$.

For the other $n\in J$ we have $\lcm(n,k_1)\le k_1n\le x^{1/2}\lambda^{B+1}$ and
$\log(z_n/\lcm(n,k_1))\ge(\frac12-2\eps)\lambda$, and \eqref{eq:BT} bounds the number of $p$ by
\[
\frac{2z_n}{\varphi(\lcm(n,k_1))\,(\frac12-2\eps)\lambda}=\frac{4}{1-4\eps}\cdot\frac{z_n\,h(n)}{\lambda} .
\]
Therefore
\begin{equation}\label{eq:N2a}
\mathsf N_2\ \le\ \frac{4}{(1-4\eps)\lambda}\sum_{p_0>x^{\beta}}\ \sum_{\substack{n\in J\\ p_0\mid n}}z_n\,h(n)\ +o(x/\lambda).
\end{equation}
Let $z(t)$, for real $t>0$, be the length of
$(x,2x]\cap\bigl((tM_1+a)/c,(2tM_1+a)/c\bigr]$; it is continuous, piecewise linear, at most $x$,
of variation at most $2x$, it vanishes outside $J$, and $z(n)=z_n$. Exchanging the order of
integration,
\[
\int_0^{\infty}z(t)\,\frac{dt}{t}=\int_x^{2x}\int_0^\infty\mathbf 1\bigl[tM_1<cs-a\le2tM_1\bigr]\frac{dt}{t}\,ds=x\log2 ,
\]
and the same holds for $t\mapsto z(p_0t)$. Let $p_0$ be a prime with
$x^{\beta}<p_0\le x^{1/2-\eps'}$. By Lemma~\ref{lem:h}(c) and (e), applied on the range of
$n'=n/p_0$, which begins above $x^{\eps'}/2$,
\[
\sum_{\substack{n\in J\\ p_0\mid n}}z_nh(n)\le\frac{1}{p_0-1}\sum_{n'}z(p_0n')h(n')=\frac{\kappa\,x\log2}{p_0-1}\,(1+o(1)).
\]
For $x^{1/2-\eps'}<p_0<\sup J$ the same sum is at most $xC_h/(p_0-1)$ by Lemma~\ref{lem:h}(c) and
(d), since $\sup J/\inf J<5$; and $\sum1/(p_0-1)$ over these primes is $O(\eps')+o(1)$, because
$\log\sup J=(\frac12+o(1))\lambda$. Finally
$\sum_{x^{\beta}<p_0\le x^{1/2-\eps'}}\frac{1}{p_0-1}\le\log\frac{1}{2\beta}+o(1)$. Inserting this in
\eqref{eq:N2a} and using \eqref{eq:N} in the form $\kappa x\log 2=(1+o(1))\mathsf N\lambda$,
\begin{equation}\label{eq:N2}
\mathsf N_2\le\bigl(4+O(\eps)\bigr)\Bigl(\log\frac{1}{2\beta}+O(\eps')+o(1)\Bigr)\mathsf N .
\end{equation}

\emph{Step 5: conclusion.} By \eqref{eq:N1} and \eqref{eq:N2} the number of good pairs is at least
\[
\mathsf N\Bigl(1-5\log\frac{1}{2\beta}-O(\eps+\eps')-o(1)\Bigr).
\]
Since $\beta>\frac12\ee^{-1/5}$ means $5\log\frac1{2\beta}<1$, this is $\gg\mathsf N\gg x/\lambda$
once $\eps$ and $\eps'$ are small enough. In a good pair, $p\equiv r\pmod{k_1}$ and
$\Pp(cp-a)\le x^{\beta}$; and a prime $p$ occurs in at most
$\tau(F(p))\le\exp(O(\lambda/\log\lambda))$ pairs. So at least $x^{1-o(1)}$ primes qualify.
\end{proof}

\begin{corollary}\label{cor:supply}
Let $\bzero<\alpha<1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $a\ne0$ and $e\ge1$ are integers with $a$ even or $e$ odd, then $S(1,a,e;\alpha)$ holds.
\item If $c\ge1$ and $a\neq0$ are coprime integers, then $S(c,a,|ac|;\alpha)$ holds.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $k_1$ be the product of the odd primes dividing $e$ and not $a$. Each such prime $\ell$ has
$\ell-1\ge2$ non-zero residue classes, so there is $r$ with $r\not\equiv0$ and $r\not\equiv a$ modulo
each of them. Let $p>|a|$ be a prime with $p\equiv r\pmod{k_1}$, and let $\pi$ be a prime dividing $e$.
If $\pi\mid a$, then $\pi\nmid p-a$. If $\pi$ is odd and $\pi\nmid a$, then $\pi\mid k_1$ and
$p\not\equiv a\pmod\pi$. The case $\pi=2\nmid a$ does not occur, because then $a$ would be odd and
$e$ even. So $\gcd(p-a,e)=1$. By Proposition~\ref{prop:supply} with $c=1$, with $x/2$ in place of
$x$ and with $\beta=\min(\alpha,\frac{9}{20})>\bzero$, there are at least $x^{1-o(1)}$ such primes
in $(x/2,x]$ with $\Pp(p-a)\le(x/2)^{\beta}\le x^{\alpha}$.

(b) For every prime $p\nmid a$ we have $\gcd(cp-a,ac)=1$. Apply Proposition~\ref{prop:supply} with
$k_1=1$ in the same way.
\end{proof}

\begin{remark}[Supplies at every exponent]\label{rem:everyexp}
The following statements assert, or imply, $S(1,a,e;\alpha)$ for every $\alpha>0$. None of them is
refereed; we
use them only through the hypothesis of Theorem~\ref{thm:supplycount}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $a=1$, $e=1$: OpenAI \cite[Theorem~1.2]{OAI}: for every fixed $0<\delta<\frac14$ there are at
least $x^{1-o(1)}$ primes $p\in(2x,5x]$ with $\Pp(p-1)\le x^{\delta}$. A supply of this
kind ($\delta<\frac14$, primes in $(2x,33x]$) is proved inside the formal development \cite{KKHH};
Granville and Claude \cite{GC} take theirs from another OpenAI preprint \cite{OAI2}, which gives
$\#\{p\le x:\Pp(p-1)\le x^{1/u}\}\sim\rho(u)\pi(x)$ for every fixed $u\ge1$, where $\rho$ is the
Dickman function.
\item $a=-1$, $e=1$: Li and Zhuang \cite[Theorem~1.4]{LZ}: the same statement for $\Pp(p+1)$, with
$p\in(2x-2,5x]$, which they state assuming the argument of \cite{OAI}.
\item $a=1$ and $e$ odd: Padhi \cite[Theorem~2]{Pad}: under GRH, for every fixed
$0<\delta<\frac14$ there are $x^{1-o(1)}$ primes $p\in(2x,5x]$ such that every prime factor of $p-1$
is at most $x^{\delta}$ and does not divide $e$.
\item Every $a\neq0$, $e=1$: this can be deduced from Theorem~3 of Hughes \cite{Hug}, which, for
every fixed $0<\eta<\frac12$, every fixed $\nu\ne0$ and every multiplicative function $f$ with
$|f|\le1$, compares $\sum_{p\le x}(\log p)f(p+\nu)$ with $\sum_{n\le x}\Lambda_w(n)f(n+\nu)$, where
$\Lambda_w(n)=\prod_{q\le w}\frac{q}{q-1}$ (a product over primes) if $n$ has no prime factor
$q\le w$ and $\Lambda_w(n)=0$ otherwise, for any $w$ with
$(\log x)^{B_0}\le w\le\exp((\log x)^{1/2})$ and an absolute constant $B_0$, with an error
$O_{\eta,\nu}(x(\log x)^{-1/2+\eta})$. One takes $\nu=-a$ and for $f$ the indicator function of
the integers free of prime factors above $x^{\alpha}$; since $\Lambda_w$ takes a single non-zero
value, what remains is a lower bound of the right order for the
number of $n\le x$ free of prime factors up to $w$ with $n-a$ free of prime factors above
$x^{\alpha}$, which is a sieve problem about integers. We do not reproduce this deduction, which has not been refereed;
Theorem~\ref{thm:supplycount} is stated with the supply as a hypothesis.
\end{enumerate}
In (1)--(3) the primes lie in $(2x-2,5x]\subset(\sqrt{5x},5x]$ and the bound $x^{\delta}$ is at most
$(5x)^{\delta}$, so the statements give $S(1,a,e;\delta)$ in the sense of
Definition~\ref{def:supply}.
\end{remark}

\section{Proofs of the theorems}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:supplycount}]
Apply Proposition~\ref{prop:count} with $c=1$, $u=b$, $v=1$, $M_0=1$ and $B_0=2|ab|$. Let
$n\in\cN(T)$. Then $n$ is squarefree and composite, its prime factors exceed $2|ab|$, so that
$n$ is prime to $2ab$ and $n\ne b$, and $n\equiv b\pmod{p-a}$ for every prime $p\mid n$. So $n$ is
an $(a,b)$-Carmichael number prime to $b$, and $\Cc_{a,b}(T)\ge|\cN(T)|\ge T^{1-\alpha-o(1)}$. If the
hypothesis holds for every $\alpha>0$, this gives $\Cc_{a,b}(T)\ge T^{1-o(1)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(i) is Lemma~\ref{lem:forced}(4). (ii) By Corollary~\ref{cor:supply}(a) with $e=|b|$,
$S(1,a,|b|;\alpha)$ holds for every $\alpha\in(\bzero,\frac12)$; apply
Theorem~\ref{thm:supplycount} with $\alpha<\bzero+\eps$. (iii) By Lemma~\ref{lem:published},
$S(1,a,|b|;\alpha)$ holds for $\alpha=0.2961$, and for every $\alpha>15/(32\sqrt{\ee})$ if $a>0$; apply
Theorem~\ref{thm:supplycount}. The numbers produced in the proof of
Theorem~\ref{thm:supplycount} are prime to $2ab$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:factor}]
(i)$\Rightarrow$(ii) is Lemma~\ref{lem:factornec}, and (iii)$\Rightarrow$(i) is clear. Assume GRH
and (ii), and put $M_0=\lcm\{|\ell-a|:\ell\mid m_0\}$ ($M_0=1$ if $m_0=1$). By (ii), no prime factor
of $m_0$ equals $a$, and $\gcd(M_0,bm_0)=1$. Since $a$ is even or $b$ is odd, and $m_0$ is odd, $a$
is even or $bm_0$ is odd, so $S(1,a,|b|m_0;\alpha)$ holds for every $\alpha\in(\bzero,\frac12)$ by
Corollary~\ref{cor:supply}(a). Apply Proposition~\ref{prop:count} with $c=1$, $u=b$, $v=m_0$, this
$M_0$, and $B_0=2|ab|m_0$. For $n'\in\cN(T/m_0)$ put $n=m_0n'$. Then $n\le T$ is squarefree and
composite, prime to $b$, and $n\neq b$. For a prime $p\mid n'$, $p-a$ divides $m_0n'-b=n-b$. For a
prime $\ell\mid m_0$, $\ell-a$ divides $M_0$, which divides $m_0n'-b$. So $n$ is an
$(a,b)$-Carmichael number prime to $b$ and divisible by $m_0$, and their number up to $T$ is at
least $|\cN(T/m_0)|\ge T^{1-\alpha-o(1)}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:Q4}]
Take $b=a$ and $m_0=Q$ in Theorem~\ref{thm:factor}. Condition (ii) holds: $Q$ is odd and prime to
$a$, and $\gcd(Q-a,aQ)=1$ because $\gcd(Q-a,a)=\gcd(Q,a)=1=\gcd(Q-a,Q)$. The last assertion is
Lemma~\ref{lem:forced}(4).
\end{proof}

The next statement completes the answer to the first half of Wright's Question~4; the numbers it
produces are not prime to $a$.

\begin{proposition}\label{prop:Qdividesa}
Let $a\neq 0$ be an integer and $Q$ a prime.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $Q=a$, or if $Q=2$ and $a$ is odd, no $(a,a)$-Carmichael number is divisible by $Q$.
\item Assume GRH. If $Q$ divides $a$ and $Q\ne a$, then for every $\eps>0$ and all large $T$ there
are at least $T^{0.7039-\eps}$ $(a,a)$-Carmichael numbers $n\le T$ divisible by $Q$, and at least
$T^{1-15/(32\sqrt{\ee})-\eps}$ if $a>0$.
\end{enumerate}
Together with Corollary~\ref{cor:Q4}: under GRH, a prime $Q$ divides infinitely many
$(a,a)$-Carmichael numbers if and only if $Q\neq a$ and ($Q$ is odd or $a$ is even).
\end{proposition}

\begin{proof}
(i) No prime factor of an $(a,a)$-Carmichael number equals $a$, and if $a$ is odd then $n\equiv a$
is odd by Lemma~\ref{lem:forced}(3). (ii) Write $a=Qa'$; then $a'\ne1$, and $a'\neq 0$. Apply
Proposition~\ref{prop:count} with $c=1$, shift $a$, $u=a'$, $v=1$, $M_0=|a'-1|$ and $B_0=2|a|$.
Here $\gcd(M_0,a')=1$, and $S(1,a,|a'|;\alpha)$ holds for the exponents $\alpha$ of
Lemma~\ref{lem:published}, since every prime factor of $a'$ divides $a$. For $n'\in\cN(T/Q)$ put
$n=Qn'$; it is squarefree, composite and different from $a$. We have $n-a=Q(n'-a')$. The prime $Q$
satisfies $Q-a=Q(1-a')$, which divides $Q(n'-a')$ because $M_0\mid n'-a'$. A prime $p\mid n'$
satisfies $p-a\mid n'-a'$, hence $p-a\mid n-a$. So $n$ is an $(a,a)$-Carmichael number divisible by
$Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rational}]
By Corollary~\ref{cor:supply}(b), $S(\alpha_2,\alpha_1,|\alpha_1\alpha_2|;\alpha)$ holds for every
$\alpha\in(\bzero,\frac12)$. Apply Proposition~\ref{prop:count} with $c=\alpha_2$, $a=\alpha_1$,
$u=\alpha_1$, $v=\alpha_2$, $M_0=1$ and $B_0=|\alpha_1|\alpha_2$. Every $N\in\cN(T)$ is squarefree,
composite, prime to $\alpha_1\alpha_2$, and satisfies $\alpha_2N\equiv\alpha_1$ modulo
$\alpha_2p-\alpha_1$ for every prime $p\mid N$; and $N\neq\alpha$ because $\alpha$ is not an integer.
So $N$ is an $\alpha$-Korselt number.
\end{proof}

\section{Examples}\label{sec:examples}

Table~\ref{tab:census} gives, for $a,b\in\{\pm1,\pm2,\pm3\}$, the number of $(a,b)$-Carmichael
numbers prime to $b$ below $10^{8}$ and the least of them. It was obtained by testing every
squarefree composite $n\le10^{8}$; two independently written programs agree in all $36$ cells, the
entries for $(1,1)$ and $(-1,-1)$ agree with the known counts of Carmichael and Lucas--Carmichael
numbers, and each least element was verified again from Definition~\ref{def:ab} with a third
program. The eight cells with $a$ odd and $b$ even are empty, as Theorem~\ref{thm:main}(i)
requires. Three further cells have no element below $10^{8}$: $(-2,3)$, $(-2,-3)$ and $(-1,-3)$.
In these cells $3$ divides $b$ and not $a$, so every prime factor $p$ must satisfy
$p\not\equiv a\pmod 3$ (Lemma~\ref{lem:forced}(1)), which leaves one residue class modulo $3$ and
makes small examples rare, as in the five other cells with $3\mid b$ and $3\nmid a$, which have
between $1$ and $11$ elements; Theorem~\ref{thm:main}(ii) asserts, under GRH, that there are infinitely
many. Examples with more prime factors are found by a direct search for a product of primes in the
admissible class that lies in the class of $b$ modulo the least common multiple of the numbers
$p-a$:
\begin{align*}
(-1,-3):\quad & 67\cdot79\cdot109\cdot139\cdot181\cdot271\cdot307\cdot373\cdot439\cdot571\cdot727\\
& {}\cdot3229\cdot3457\cdot3739\cdot4759,\\
(-2,3):\quad & 53\cdot113\cdot131\cdot173\cdot251\cdot383\cdot389\cdot2273\cdot21503\cdot23021\\
& {}\cdot43223\cdot46187\cdot79133,\\
(-2,-3):\quad & 47\cdot53\cdot83\cdot89\cdot113\cdot173\cdot383\cdot389\cdot593\cdot929\cdot1103\cdot1307\\
& {}\cdot1493\cdot1613\cdot2273\cdot2693\cdot21503\cdot23021\cdot28403\cdot46187\\
& {}\cdot51203\cdot60773\cdot79133 .
\end{align*}
These three integers have $41$, $42$ and $75$ decimal digits, and each has been checked from the
definition.

\begin{table}[ht]
\centering
\begin{tabular}{@{}r|rrrrrr@{}}
\toprule
$a\backslash b$ & $-3$ & $-2$ & $-1$ & $1$ & $2$ & $3$\\
\midrule
$-3$ & $68$ & -- & $89$ & $107$ & -- & $78$\\
     & {\footnotesize$1885$} & & {\footnotesize$55$} & {\footnotesize$65$} & & {\footnotesize$1235$}\\
$-2$ & $0$ & $23$ & $29$ & $27$ & $20$ & $0$\\
     & & {\footnotesize$3913$} & {\footnotesize$299$} & {\footnotesize$91$} & {\footnotesize$21827$} & \\
$-1$ & $0$ & -- & $323$ & $245$ & -- & $3$\\
     & & & {\footnotesize$399$} & {\footnotesize$385$} & & {\footnotesize$3006259$}\\
$1$  & $11$ & -- & $226$ & $255$ & -- & $3$\\
     & {\footnotesize$7565$} & & {\footnotesize$15$} & {\footnotesize$561$} & & {\footnotesize$50963$}\\
$2$  & $1$ & $35$ & $36$ & $40$ & $30$ & $2$\\
     & {\footnotesize$2421097$} & {\footnotesize$273$} & {\footnotesize$65$} & {\footnotesize$21$} & {\footnotesize$1595$} & {\footnotesize$1579753$}\\
$3$  & $133$ & -- & $149$ & $144$ & -- & $139$\\
     & {\footnotesize$77$} & & {\footnotesize$35$} & {\footnotesize$85$} & & {\footnotesize$35$}\\
\bottomrule
\end{tabular}
\medskip
\caption{For each pair $(a,b)$: the number of $(a,b)$-Carmichael numbers $n<10^{8}$ with
$\gcd(n,b)=1$ (first line) and the least such $n$ (second line). A dash marks the pairs with $a$ odd
and $b$ even, for which there is none by Theorem~\ref{thm:main}(i).}\label{tab:census}
\end{table}

The counts in Table~\ref{tab:census} are far from the bounds of Theorem~\ref{thm:main}, as is
already the case for Carmichael numbers: the theorems concern integers with many prime factors,
which do not exist in the range of the table.

\section{Further remarks}\label{sec:remarks}

\begin{remark}[The auxiliary prime of Wright and of Banks and Pomerance]\label{rem:root}
For $b=a$ there is another way to reach the class of $a$. Choose, by Linnik's theorem, a prime
$p_0\equiv a\pmod{L'}$ with $\log p_0\ll\log L'$, and look for a product $w$ of primes of the
supply with $w\equiv1\pmod{p_0-a}$; then $n=p_0w$ satisfies $n\equiv a\pmod{p_0-a}$, and $p-a$
divides $L'$, which divides $p_0-a$, for the primes $p\mid w$. This is the construction of Wright
\cite[p.~3 and Section~6]{W15} (and, for Carmichael numbers in a residue class, of Banks and Pomerance \cite{BP});
with it the target of the count is the class $1$, as in \cite{GC}, in the larger group
$(\Z/(p_0-a)\Z)^{\times}$. Under GRH it gives the same exponents as Theorem~\ref{thm:main}(iii),
since $\log(p_0-a)=O(\log L')$. It is how we first obtained the case $b=a$. Theorem~\ref{thm:equi} makes it unnecessary, and it does not reach a
class $b\ne a$.
\end{remark}

\begin{remark}[The bound for character sums]\label{rem:GCbound}
Granville and Claude use the bound $\sum_{p\le Y}\psi(p)\ll Y^{1/2}\log^{2}(DY)$ for non-principal
characters $\psi$ of modulus at most $D^{2}$ \cite[(2.1)]{GC}. With $\log D\approx Y^{\alpha}$ this
is non-trivial only for $\alpha<\frac14$, which suffices for them, since their supply is available
at every exponent. Lemma~\ref{lem:grh} has $\log D$ to the first power, so that every exponent
$\alpha<\frac12$ is allowed; this is needed for the exponents $0.2961$ and $15/(32\sqrt{\ee})$ of
\cite{BH} and \cite{Lic} and for the exponent $\bzero$ of Proposition~\ref{prop:supply}.
\end{remark}

\begin{remark}[What is not treated]\label{rem:not}
We have counted $(a,b)$-Carmichael numbers prime to $b$, and, for $b=a$, those divisible by a prime
factor of $a$ (Proposition~\ref{prop:Qdividesa}). We do not determine here, for general $(a,b)$,
which integers $m_0$ sharing a factor with $b$ divide infinitely many $(a,b)$-Carmichael numbers;
by Remark~\ref{rem:trivial} this includes trivial families. The case $b=0$ is of a different
nature, because $0$ is not a unit modulo $p-a$; for $a=1$ and $b=0$, the integers $2$, $6$, $42$ and $1806$ are the only squarefree integers $n>1$
with $p-1\mid n$ for all primes $p\mid n$: Halbeisen and Hungerb\"uhler \cite[Theorem~3.1]{HH}
give a proof, which they describe as new and simpler than that of their earlier paper with
L\"auchli \cite{HHL}, where by their account the result is shown. Halbeisen and Hungerb\"uhler
\cite[remark on p.~13]{HH} read the remark of
\cite{AGP} quoted in Section~\ref{sec:intro}, which excludes only $b$ other than $0$ or $1$, as a
claim for $b=0$ as well as $b=1$, and pointed out that for $a=1$ and $b=0$ there are only finitely
many such numbers. The second half of Wright's Question~4, the count
$X^{1-o(1)}$, is obtained here only under the supply hypothesis of
Theorem~\ref{thm:supplycount}, and only for the count of all $(a,a)$-Carmichael numbers; under GRH
alone our exponents are those of Theorem~\ref{thm:main}. Wright \cite[Theorem~1]{W26} has a count
of that strength under his hypothesis on the least prime in a progression. For $b=a$ the
construction, with the root prime of Remark~\ref{rem:root}, has been formalised in Lean on the
Prove2Me platform (\url{https://prove2.me/theorems/b343f4bd-50ab-5d59-a44e-15f8abe7497e}); there
the count $\Cc_{a,a}(T)=T^{1-o(1)}$ is stated without hypotheses, because it rests on the
platform's formal proof of GRH (OpenAI, December 2026), used in place of a hypothesis, and on the
platform's formalisation of Theorem~3 of \cite{Hug}, which itself uses that formal proof of GRH;
neither Hughes's paper nor these formal proofs have been refereed. The formalisation of the
statements of the present paper is described in Section~\ref{sec:formal}.
\end{remark}

\section{Formal verification}\label{sec:formal}

The theorems, propositions, lemmas and corollaries of Sections~\ref{sec:intro}--\ref{sec:proofs},
the four displays \eqref{eq:BH}--\eqref{eq:BT} and the divisor bound quoted in
Section~\ref{sec:supply}, have been written in Lean~4 (version~4.33.1, with Mathlib), and their proofs have been accepted by the verifier of the Prove2Me platform; the
remarks are not formalised. These twenty-five formal statements and their proofs were written by
the AI systems named in the disclosure below, at the author's direction: this is a machine check
of the mathematics by the systems that wrote it, not a reading by other people. The proofs rest on
Mathlib and on theorems of the platform written by others. Each of the twenty-five formal
statements was compared with the text of this paper by a session that had not written it; the
auxiliary theorems into which the longer proofs are divided were not. The proofs were verified by
the platform. The nineteen formal statements whose proofs do not rest on a formal proof of GRH (those
marked H or U in Table~\ref{tab:formal}) were also compiled outside the platform, with the standard Lean
toolchain (version~4.33.1) and Mathlib, from an empty build directory and together with every platform
theorem and definition on which their accepted proofs depend, with no error; for each of them Lean's
\texttt{\#print axioms} lists only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The six marked P were
not compiled outside the platform. The project's page on the platform is \url{https://prove2.me/missions/30385f4b-8518-4280-974e-7415bbab8a7e}. The Lean files of these statements and proofs are in the public repository
\url{https://github.com/vincentmele/math-proofs} (folders \texttt{lean/} and \texttt{prove2me/abcarmichael/}):
for the nineteen with every platform theorem and definition they rest on, for the six marked P their statements
and accepted proofs only.

Table~\ref{tab:formal} gives, for each statement, the name of its formal counterpart and the way
in which the generalised Riemann hypothesis enters its formal proof. Each of them has a public
page on the platform that shows the formal statement and its status; the pages of the five main
statements are
{\small
\begin{itemize}[leftmargin=1.2em]
\item Theorem~\ref{thm:main}(i)--(ii):\\
\url{https://prove2.me/theorems/a874f61f-34a9-57b0-8e07-b555d572779a}
\item Theorem~\ref{thm:main}(iii):\\
\url{https://prove2.me/theorems/c5a4686f-14dc-5dec-bf47-c5e723e8953a}
\item Theorem~\ref{thm:supplycount}:\\
\url{https://prove2.me/theorems/6bcb867b-3ef4-5ed9-a1a8-d74d5ff10240}
\item Theorem~\ref{thm:factor}:\\
\url{https://prove2.me/theorems/f6c2a76c-ad3d-5c25-97bb-01c4f1cce50b}
\item Theorem~\ref{thm:rational}:\\
\url{https://prove2.me/theorems/4e171d62-dec4-5c92-92c2-a3e84cabf1c1}
\end{itemize}\par}
In the formal statements GRH is the hypothesis that $L(s,\chi)\neq0$ for every Dirichlet character
$\chi$ and every $s$ with $\re s>\frac12$, the point $s=1$ being excepted when $\chi$ is principal.
The entries of the last column of Table~\ref{tab:formal} mean the following.
\begin{itemize}
\item[H] \emph{GRH as a hypothesis.} The formal proof uses GRH only through that hypothesis, and
no formal proof of GRH is among the theorems on which it depends. This is the case for
Theorem~\ref{thm:main}(i)--(ii) (part (i) has no hypothesis), for Theorems~\ref{thm:supplycount},
\ref{thm:factor} and~\ref{thm:rational}, for Corollary~\ref{cor:Q4}, and for the statements of
Sections~\ref{sec:grh} to~\ref{sec:count}.
\item[U] \emph{Unconditional.} No form of GRH is used. This is the case for
Proposition~\ref{prop:supply} and the statements of Section~\ref{sec:local}, among others.
\item[P] \emph{Through a formal proof of GRH.} The formal proofs of
Theorem~\ref{thm:main}(iii), Corollary~\ref{cor:Ck}, Proposition~\ref{prop:Qdividesa},
Lemma~\ref{lem:published} and the displays \eqref{eq:BH} and \eqref{eq:Lic} take the supply of smooth shifted primes from a theorem of the platform
that holds at every exponent. That theorem is proved there from the platform's formalisation of
Theorem~3 of \cite{Hug} and from the platform's own formal proof of GRH (see
Section~\ref{ss:hyp}). For these statements, then, what has been checked by machine is the
statement relative to those formal proofs, which, like \cite{Hug}, have not been refereed.
\end{itemize}
The formal proofs follow the proofs of this paper, with these differences.
Lemma~\ref{lem:grh} is deduced by partial summation from an estimate for sums of characters over
primes that was already on the platform, stated there with GRH as a hypothesis, and not by the
contour argument of Section~\ref{sec:grh}; the formal proofs of Lemmas~\ref{lem:few}
and~\ref{lem:corr} use estimates of the same kind. Lemma~\ref{lem:published} is not derived from
\eqref{eq:BH} and \eqref{eq:Lic}: the two displays are formal theorems, proved by the route
described under~P, and the proofs of Baker and Harman and of Lichtman themselves have not been
formalised. Proposition~\ref{prop:supply} is proved with a form of the Bombieri--Vinogradov
theorem at level $x^{1/2-\eta}$ and a Brun--Titchmarsh inequality with the constant
$2+\varepsilon$; the displays \eqref{eq:BV} and \eqref{eq:BT} as printed are formal theorems too,
proved unconditionally, and no other formal proof of this development uses them. The formal proof
of \eqref{eq:BT} uses the weighted large sieve, after Montgomery and Vaughan, and was written
without consulting \cite{MV}. In the formal \eqref{eq:BV}, $\li(y)$ is
$\int_2^y\mathrm{d}t/\log t$.

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Formal name & GRH\\
\midrule
Theorem~\ref{thm:main}(i)--(ii) & \texttt{classification} & H\\
Theorem~\ref{thm:main}(iii) & \texttt{count\_rad} & P\\
Corollary~\ref{cor:Ck} & \texttt{gen\_carmichael} & P\\
Theorem~\ref{thm:supplycount} & \texttt{count\_of\_supply} & H\\
Theorem~\ref{thm:factor} & \texttt{prescribed\_factor} & H\\
Corollary~\ref{cor:Q4} & \texttt{wright\_question\_4} & H\\
Theorem~\ref{thm:rational} & \texttt{rational\_korselt} & H\\
Lemma~\ref{lem:forced} & \texttt{forced\_conditions} & U\\
Lemma~\ref{lem:factornec} & \texttt{factor\_necessary} & U\\
Lemma~\ref{lem:grh} & \texttt{grh\_prime\_sum} & H\\
Lemma~\ref{lem:few} & \texttt{few\_exceptional} & H\\
Lemma~\ref{lem:corr} & \texttt{correction\_primes} & H\\
Theorem~\ref{thm:equi} & \texttt{equidistribution} & H\\
Proposition~\ref{prop:count} & \texttt{counting\_proposition} & H\\
\eqref{eq:BH} & \texttt{ACarmichael.baker\_harman\_theorem\_1} & P\\
\eqref{eq:Lic} & \texttt{lichtman\_theorem\_1\_1} & P\\
Lemma~\ref{lem:published} & \texttt{published\_supply} & P\\
\eqref{eq:BV} & \texttt{bombieri\_vinogradov} & U\\
\eqref{eq:BT} & \texttt{brun\_titchmarsh\_mv} & U\\
the divisor bound & \texttt{divisor\_bound} & U\\
Lemma~\ref{lem:phimean} & \texttt{phi\_reciprocal\_mean} & U\\
Lemma~\ref{lem:h} & \texttt{h\_weight\_lemma} & U\\
Proposition~\ref{prop:supply} & \texttt{supply\_in\_class} & U\\
Corollary~\ref{cor:supply} & \texttt{supply\_corollary} & U\\
Proposition~\ref{prop:Qdividesa} & \texttt{prime\_dividing\_a} & P\\
\bottomrule
\end{tabular}
\caption{The formal counterparts of the statements of this paper on the Prove2Me platform. The
names are in the namespace \texttt{ABCarmichael}, except the one shown with another prefix. Last
column: H, GRH enters only as a hypothesis; U, unconditional; P, the formal proof passes through
the platform's formal proof of GRH.}\label{tab:formal}
\end{table}

\clearpage
\section*{AI assistance disclosure}

This work was carried out with Anthropic's Claude models, working as research agents under the
author's direction. The models proposed the reduction of the problem to a count of subset products
in a prescribed residue class, wrote the proofs and the text, ran the computations of
Section~\ref{sec:examples}, wrote the Lean formalisations described in
Section~\ref{sec:formal} and in Remark~\ref{rem:not}, which were submitted to the Prove2Me
platform at the author's direction, and reviewed one another's work in separate sessions. The author set the
questions, directed the work and is responsible for the content. The proofs have been checked by
independent model sessions; they have not been refereed.

\end{document}